\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage[margin=2.2cm]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\CF}{\mathrm{CF}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\DeclareUrlCommand\leanid{\urlstyle{tt}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\etab}{\eta_{b}}
\newcommand{\etaP}{\eta_{P}}
\newcommand{\etac}{\eta_{c}}

\title{Exact noise thresholds of the minimal state-independent contextuality set:\\
critical state, full noise profile, and a machine-checked gap\\ between contextuality and incompatibility}
\author{Igor Postanovsky\thanks{Independent researcher, Germany.
ORCID: \href{https://orcid.org/0009-0000-5338-7809}{0009-0000-5338-7809}.}}
\date{Version 2, 2 October 2026}

\begin{document}
\emergencystretch=3em 
\maketitle

\begin{abstract}
We determine exact noise thresholds for the Yu--Oh set of 13 rays, the smallest state-independent contextuality
set. In our main noise model (model~A) the outcome statistics of every context are mixed with the
uniform distribution with weight~$\eta$. (i)~Every state admits a Kochen--Specker (KS) noncontextual model if and only
if $\eta\ge3\sqrt{33}-17\approx0.2337$; the critical state is $\psi\propto(1,1,(\sqrt{33}-5)/2)$, and the maximal
state-dependent relative violation is $(\sqrt{33}-3)/9$. (ii)~The largest contextual fraction over all states is
given in closed form for every $\eta$. (iii)~Under
independent bit flips the same state is critical, with threshold $1-\sqrt{18-3\sqrt{33}}$. (iv)~The sixteen noisy
contexts become jointly measurable at $\eta_c\in(0.50274,\,0.50567]$, so on an interval
starting at $3\sqrt{33}-17$ every state is noncontextual while the measurements are incompatible; KS-consistent joint
measurability needs $\eta>0.54756$, a strict separation that also
holds for Mermin's star and the Mermin--Peres square, whose KS-consistent threshold is exactly
$(63+\sqrt{17})/114$. (v)~For independent detector losses the efficiency thresholds are exactly $(4-\sqrt6)/2$ for all
states and $(13+\sqrt{1033})/48$ for state-independent tests. All model-A thresholds are instances of a general
formula $V/(1+V)$. For other scenarios the all-state threshold is exactly $2/5$ for the
Mermin--Peres square, $2/7$ for CEG-18, and $(108-44\sqrt5)/31$ for Kernaghan's 20 rays, attained at exactly six
states. The methods are standard; what is new is the exact values and their certification: items (i)--(iv), the
contextual side of $(4-\sqrt6)/2$ and the formula $V/(1+V)$ are proved in Lean~4
with Mathlib, by certificates over $\Q$, $\Q(\sqrt2)$, $\Z[\sqrt3]$, $\Z[i]$, $\Q(\sqrt{17})$, $\Q(\sqrt{33})$ and
$\Q(\sqrt{33},\sqrt{18-3\sqrt{33}})$ checked by the kernel; the other values, by exact certificates outside Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

Contextuality and measurement incompatibility are two resources of quantum theory that are closely related but not
equivalent \cite{Budroni2022,Guhne2023}. Kochen--Specker (KS) contextuality of a state requires, in particular,
measurements that are not jointly measurable; conversely, incompatible measurements need not produce contextual
statistics. For unsharp measurements this gap has been discussed since the early work on joint measurability and
contextuality \cite{LSW2011,Kunjwal2014}; for sharp (projective) measurements Xu and Cabello characterised when
incompatibility structures give rise to contextuality \cite{XuCabello2019}; and, in the opposite direction and in
Spekkens' generalised sense, Selby et al.\ showed that contextuality can arise without any incompatibility
\cite{Selby2023}. Tavakoli and Uola showed that incompatibility is necessary and sufficient for operational
(Spekkens) contextuality \cite{TavakoliUola2020}; this does not contradict \cite{Selby2023}, because the two results
concern different scenarios: in \cite{TavakoliUola2020} joint measurability is equivalent to the existence of a
preparation-noncontextual model for all states, whereas \cite{Selby2023} exhibits generalised contextuality in a
scenario without incompatible measurements. Both notions of noncontextuality differ from the KS notion used
here, and so does the resulting notion of joint measurability (Definition~\ref{def:jm}).

The purpose of this paper is quantitative and formal. We take the 13
rays of Yu and Oh, the smallest set of rays exhibiting state-independent contextuality \cite{YuOh2012,CKP2016}, add the simplest noncontextual noise to its measurements, and ask for the exact
noise levels at which (a) all states become noncontextual and (b) various families of noisy measurements become
jointly measurable. The exact statements of the case study are proved in Lean~4 \cite{Lean4} with Mathlib
\cite{mathlib20}, except those marked ``outside Lean'', which rest on exact certificates checked in Python; the Lean
proofs are certificates (rational or quadratic-irrational decompositions and dual witnesses)
whose finite checks are carried out by the Lean kernel.

\paragraph{Results and structure.} Section~\ref{sec:setting} fixes the setting and states the general threshold
formula $V/(1+V)$ for an arbitrary finite scenario and noise that mixes in a fixed noncontextual model
(Theorem~\ref{thm:ratio}), of which all noncontextuality thresholds of model~A below are instances. Section~\ref{sec:case} contains the
case study: the recovered value $8/83$ at $I/3$ (Proposition~\ref{prop:T85}), the all-state threshold
$3\sqrt{33}-17$ and the state-dependent violation $(\sqrt{33}-3)/9$ (Theorem~\ref{thm:T98}, Corollary~\ref{cor:VSD}),
the full noise profile $b(\eta)$ (Theorem~\ref{thm:beta}), a second noise model
(Section~\ref{sec:flip}), inefficient detectors with the exact efficiency thresholds $(4-\sqrt6)/2$ for all states
and $(13+\sqrt{1033})/48$ for state-independent tests (Section~\ref{sec:det}), the thresholds for bases, pairs and dichotomies (Propositions~\ref{prop:T95}--\ref{prop:T100}),
the brackets for standard and KS-consistent joint measurability of the contexts with their strict separation
(Propositions~\ref{prop:T105} and~\ref{prop:etaA}), and the window with the resulting hierarchy of thresholds
(Corollary~\ref{cor:window}, Section~\ref{sec:hier});
Table~\ref{tab:claims} lists the Lean counterparts. Section~\ref{sec:atlas} compares with model-A thresholds of other
contextuality scenarios and determines the all-state thresholds of the Mermin--Peres square and of CEG-18 exactly
(Propositions~\ref{prop:mpall} and~\ref{prop:cegall}) and that of Mermin's star up to $[16/31,13/25]$; it adds
Kernaghan's 20 rays, whose all-state threshold we determine exactly, $(108-44\sqrt5)/31$, together with its six critical
states, none of which is a ray of the set (Proposition~\ref{prop:kern20}), and the two-qubit doily, with the exact threshold $4/9$ of $|00\rangle$ and the state-independent threshold $2/5$, both in Lean;
Section~\ref{sec:lean} describes the verification, and Section~\ref{sec:open} discusses
interpretation, experiments and open problems.

\paragraph{What is known and what is ours.} We try to be explicit about the limits of novelty. The phenomenon
``incompatible but KS-noncontextual'' is known qualitatively. Already for a qubit, the measurements of $\sigma_x$
and $\sigma_z$ are incompatible, while the scenario with the two contexts $\{\sigma_x\}$ and $\{\sigma_z\}$ (no shared
element) admits a noncontextual model for every state, since any pair of single-context marginals is a product
mixture of deterministic assignments; for unsharp measurements, where contextuality needs at least three pairwise
jointly measurable observables, see \cite{LSW2011,Kunjwal2014,YuOh2013}. Our window is a quantitative example: its
ends are the exact noncontextuality threshold $3\sqrt{33}-17$ and the incompatibility threshold $\etac$ of the contexts,
which we bracket to within $3\cdot10^{-3}$ ($0.50274<\etac\le0.50567$, both bounds in Lean; to within
$5.2\cdot10^{-7}$ by exact certificates outside Lean), so the ends differ by a factor of more than two. The value $8/83$ is implicit in \cite{Kleinmann2012}. The reduction of the
three-pair problem to a qubit trine with a flag makes the value $1/2$ for KS-consistent joint measurability known in
essence \cite{LSW2011,LSW2017Erratum,KunjwalGhosh2014,Busch1986}. The linear-programming characterisation of noncontextuality and the
semidefinite-programming formulation of incompatibility robustness are standard \cite{ABM2017,HKR2015,DFK2019,Uola2015},
and so is the threshold formula $V/(1+V)$ for white noise \cite{Kleinmann2012,ABM2017}; for Theorem~\ref{thm:ratio} we
claim only its general formal version.
Exact incompatibility robustness values are known for structured families, e.g.\ mutually unbiased bases
\cite{DSFB2019} and, recently, triples of $k$-fold unbiased measurements \cite{DesignolleFarkas2026}, and
sum-of-squares methods give universal bounds \cite{Designolle2025SOS}; these concern standard joint measurability of
measurements without a Kochen--Specker structure, not the contexts of a KS set.
To our knowledge the exact values $3\sqrt{33}-17$, $(\sqrt{33}-3)/9$, the profile $b(\eta)$ with its kink $\eta_1$,
the exact bit-flip threshold $1-\sqrt{18-3\sqrt{33}}$, the exact efficiency threshold $(4-\sqrt6)/2$ for independent losses with its pentagon
witness, the optimal state-independent efficiency threshold $(13+\sqrt{1033})/48$ with its unique defaults, $(15-6\sqrt2)/17$, $2\sqrt3/9$, the bounds on $t_{12}$ and
$\etaP$, the brackets for $\etac$ and for the KS-consistent threshold $\eta^{A,\mathrm{KS}}_{JM}$ of the contexts, and
the resulting machine-checked strict separation of standard and KS-consistent joint measurability for the Yu--Oh
contexts (and for the Mermin--Peres square, with the exact values $(63+\sqrt{17})/114$ and $(34+12\sqrt2)/93$ of
Section~\ref{sec:hier}, for Mermin's star, whose standard threshold is exactly $16/25$ in Lean, and, outside Lean,
for CEG-18), and the all-state bracket $[16/31,13/25]$ for Mermin's star have not been reported (that the two notions differ in general is known \cite{LSW2011,Guhne2023}); we base this on a screening of the works published in 2019--2026 that
cite \cite{YuOh2012} (144 works, see Section~\ref{sec:open}), which is not exhaustive. The closest works we are aware of are Zhou et
al.\ \cite{Zhou2021}, who study fixed noncontextuality inequalities for the Yu--Oh rays, and Wang, Xu and Wang
\cite{WangXuWang2026}, who study optimal \emph{state-independent} inequalities with imperfect devices, built from
the correlators of the contexts. At perfect detection efficiency their error model is our model~F: each observable
$I-2\Pi_x$ is replaced by $(1-2\varepsilon)(I-2\Pi_x)$, i.e.\ every bit is flipped with probability $\varepsilon=\eta/2$.
According to the code and data deposited with \cite{WangXuWang2026} \cite{WXWdata}, their best state-independent
inequalities tolerate flip rates up to $\varepsilon\approx0.02514$ at perfect detection. Proposition~\ref{prop:flip}(b)
gives the corresponding ceiling: since $I/3$ is noncontextual under model~F at $\eta=509/10000$, no inequality
whatsoever, and hence no state-independent test, detects contextuality for $\varepsilon\ge509/20000\approx0.02545$; the
exact ceiling is $\varepsilon\approx0.025435$ (Remark~\ref{rem:flip}). Our main bit-flip analysis
(Section~\ref{sec:flip}) is state-dependent and complements theirs. We are not aware of the state-dependent optimum of
Corollary~\ref{cor:VSD} or of the threshold of Theorem~\ref{thm:T98} being reported in either work.
In Section~\ref{sec:atlas}, the exact all-state thresholds $2/5$ of the Mermin--Peres square and $2/7$ of CEG-18
(Propositions~\ref{prop:mpall} and~\ref{prop:cegall}), the exact all-state threshold $(108-44\sqrt5)/31$ of Kernaghan's 20 rays with its six
critical states (Proposition~\ref{prop:kern20}),
the threshold $4/9$ of the doily at $|00\rangle$ and, in Section~\ref{sec:hier}, the bracket for joint measurability of
the eighteen dichotomies of CEG-18 are values that we have not found in the literature, obtained by standard methods
(linear and semidefinite programming with exact certificates). The state-independent thresholds $2/5$ of the doily and
$2/7$ of the $21$ rays of Lison{\v{e}}k et al.\ follow from the inequalities of \cite{Cabello2010} and \cite{LBPC2014};
we add only their tightness. The value $1/5$ of Kernaghan's set at $I/4$ is obtained by the method of
\cite{Kleinmann2012}, the model-F threshold of KCBS by direct substitution into \cite{AQBCC13}, and the exact Bell
visibilities $19/24$ and $223/273$ are the values of \cite{GPC2023}, made exact by our local models and integer Bell
inequalities; we claim no novelty for them.

\paragraph{KS noncontextuality versus the generalised framework.} A separate line of work derives noise-robust
noncontextuality inequalities from KS proofs in Spekkens' generalised framework, without assuming outcome determinism
and using operational equivalences \cite{KunjwalSpekkens2015,KunjwalSpekkens2018,KSW2017,Kunjwal2020}. Our setting is
different: noncontextuality means membership in the polytope of deterministic KS assignments, and noise acts on the
outcomes of the contexts. The numbers are therefore not comparable with the noise tolerances of those inequalities, and
we do not claim to improve on them.
Apart from the numbers, the contribution is the formal verification: every exact statement in
Section~\ref{sec:case} (except the numerical remarks and the statements marked ``outside Lean'', see
Section~\ref{sec:lean}) is a Lean theorem depending only on the standard axioms.

\paragraph{Related formal work.} We are aware of few machine-checked results on quantum foundations. Echenim and Mhalla
formalised density matrices, projective measurements, the CHSH inequality and Tsirelson's bound in Isabelle/HOL
\cite{EchenimMhalla2023}. Siddique and Mian gave exact rational certificates, with a checker proved sound in Lean~4,
for the geometric (real non-embeddability) part of the computer-assisted lower bound of 24 vectors for Kochen--Specker
sets in $\R^3$ \cite{SiddiqueMian2026}. AxQM is a Lean benchmark of proof-synthesis tasks built on a formalisation
of the finite-dimensional quantum mechanics of a standard textbook \cite{AxQM2026}. Zhao and Yu formalised the rigidity
of the CHSH game in Lean~4 \cite{ZhaoYu2026}. We are not aware of formal
proofs of noise or joint-measurability thresholds.

\paragraph{Relation to previous work of the author.} The Lean library is the one of our earlier paper on the
contextual fraction over all states \cite{Postanovsky2026CF}; there the Yu--Oh set appears without noise, with
$\CF$ ranging exactly over $[1/5,2/3]$ \cite[Thm.~20]{Postanovsky2026CF}, and robustness to noise was left open.
Here we answer that question for the Yu--Oh set: the profile $b(\eta)$ of Theorem~\ref{thm:beta} starts at
$b(0)=2/3$ and vanishes exactly at $3\sqrt{33}-17$. The present paper uses the same conventions but is self-contained. The abbreviation $\Sigma^*$ used in
the code base refers to the library and plays no role in the mathematics.

\paragraph{Changes in version 2.} Version~1 (28 September 2026) gave the state-independent efficiency threshold of
model~D1 only numerically ($\approx0.942$ for the best defaults found); version~2 determines it exactly over all $2^{13}$
choices of defaults (Proposition~\ref{prop:detSI}), and proves that the efficiency $(4-\sqrt6)/2$ of
Proposition~\ref{prop:det}, found numerically optimal in version~1, is the exact all-state threshold of model~D1
for all choices of defaults (Proposition~\ref{prop:detall}); this settles the problem on the exact detector threshold
posed in version~1, which is therefore removed from the list of open problems. It also proves that
the all-state threshold of the Mermin--Peres square is exactly $2/5$ (Proposition~\ref{prop:mpall}; version~1:
$[2/5,1/2]$) and that the all-state threshold of CEG-18 is exactly $2/7$ (Proposition~\ref{prop:cegall}; version~1: the bracket
$[2/7,0.6595]$, with the value $2/7$ only numerical), which updates
Table~\ref{tab:atlas} and Problem~\ref{prob:all}. A remark after Corollary~\ref{cor:VSD} identifies the optimal
witness of Theorem~\ref{thm:T98} as a pentagon inequality, and the bracket for $\eta^{A,\mathrm{KS}}_{JM}$ in Problem~\ref{prob:ctx}
is narrowed to width $3.5\cdot10^{-200}$ (exact certificate outside Lean). Further exact certificates outside Lean lower
the all-state upper bound for Mermin's star from $0.65003503$ to $13/25$ (Table~\ref{tab:atlas}), bracket the standard
joint-measurability threshold of CEG-18 to width $7.8\cdot10^{-18}$, strictly below its KS-consistent one
(Section~\ref{sec:hier}), give the threshold $16/151$ of Peres' 33 rays at $I/3$ (Problem~\ref{prob:other}), and
narrow the bracket for $\etac$ to width $5.2\cdot10^{-7}$ (Remark~\ref{rem:etac}) and the bracket for $\etaP$ to width
$6.0\cdot10^{-121}$ (Section~\ref{sec:T100}). \emph{Correction:} the numerical
interval $0.5056536\le\etac\le0.5056596$ stated in Remark~\ref{rem:etac} of version~1 was inaccurate; it does not
contain $\etac$, its upper end being too small by about $7\cdot10^{-7}$ (neither end of that floating-point interval was certified).
The rounded value $\etac\approx0.50566$ and the Lean bracket of Proposition~\ref{prop:T105} were correct.
Version~2 also extends Table~\ref{tab:atlas} by Kernaghan's 20 rays (all states exactly $(108-44\sqrt5)/31$, attained
only at six pure states, none of them a ray of the set, Proposition~\ref{prop:kern20}; $1/5$ at $I/4$) and the two-qubit doily ($2/5$
for every state and tight at $I/4$, $4/9$ at $|00\rangle$), adds these sets to Problem~\ref{prob:all}, the $21$ rays of
Lison{\v{e}}k et al.\ (state-independent threshold $2/7$) to Problem~\ref{prob:other}, the bracket for joint
measurability of the CEG-18 dichotomies to Section~\ref{sec:hier}, a remark on KCBS under model~F to
Section~\ref{sec:flip}, and the exact Bell visibilities $19/24$ and $223/273$ to Section~\ref{sec:T85}; all by exact
certificates outside Lean, except the thresholds of the doily, which are proved in Lean.
Version~2 extends the discussion of the error model of \cite{WangXuWang2026}, based on the code and data deposited
with it (Introduction and Section~\ref{sec:det}), rewrites the paragraph on novelty in the Introduction, extends the
paragraph on the literature search to the new scenarios (Section~\ref{sec:open}), the primary references for the
Mermin--Peres square, Mermin's star and CEG-18 and further references (e.g.\ \cite{KK2012,CSW14} in the remark after
Corollary~\ref{cor:VSD}), and makes editorial changes; apart from these, the text of version~1 is unchanged.

\section{Setting}\label{sec:setting}

\paragraph{The Yu--Oh scenario.} The 13 Yu--Oh rays in $\R^3$ \cite{YuOh2012} are the three coordinate rays $e_1,e_2,e_3$,
the six \emph{face} rays $(0,1,\pm1)$, $(1,0,\pm1)$, $(1,\pm1,0)$, and the four \emph{body} rays $(\pm1,\pm1,1)$. We
write $\Pi_x$ for the projector onto ray $x$. Their orthogonality graph has 16 maximal cliques, which are the contexts:
four bases $B_0=\{e_1,e_2,e_3\}$ and $B_i=\{e_i,(e_j+e_k)/\sqrt2,(e_j-e_k)/\sqrt2\}$ ($\{i,j,k\}=\{1,2,3\}$), and twelve
orthogonal pairs (face, body); every body ray is orthogonal to exactly three face rays. A context $c$ is measured with
local outcomes $s\in\{0,1\}^c$ (one bit per ray); the ideal effects are $B_c(s)=\Pi_x$ if $s$ is the indicator of $x$
in a basis, and $B_c(0,0)=I-\Pi_f-\Pi_b$, $B_c(1,0)=\Pi_f$, $B_c(0,1)=\Pi_b$, $B_c(1,1)=0$ for a pair $c=\{f,b\}$;
all other $B_c(s)$ vanish. The empirical model of a state $\rho$ is $e(\rho)(c,s)=\tr(\rho B_c(s))$.

\paragraph{Noncontextuality.} A deterministic assignment $g\in\{0,1\}^{13}$ defines the model $q_g(c,s)=[g|_c=s]$. We
call an empirical model \emph{(KS-)noncontextual} if it lies in the polytope $\mathcal P=\operatorname{conv}\{q_g\}$
of all $2^{13}=8192$ such models (no exclusivity constraint is imposed on $g$: noisy statistics have support on
outcomes such as $(1,1)$). The contextual fraction $\CF$ of Abramsky, Barbosa and Mansfield \cite{ABM2017} is the
minimal weight of a non-noncontextual part in a convex decomposition; $\CF(e)=0$ iff $e\in\mathcal P$, and $\CF$ is
the value of a linear program whose dual gives noncontextuality inequalities.

\paragraph{Model A (noise at the level of effects).} Let $u(c,s)=2^{-|c|}$ be the uniform distribution on the local
outcomes of each context; $u\in\mathcal P$ (take $g$ uniformly at random). Model~A with noise level $\eta\in[0,1]$ is
\[
  e_\eta(\rho)=(1-\eta)\,e(\rho)+\eta\,u .
\]
The noise term $u$ is noncontextual, $e_\eta(\rho)$ is non-signalling for every $\eta$, and it is realised by the noisy context measurements
\begin{equation}\label{eq:ctxeff}
  E^\eta_c(s)=(1-\eta)\,B_c(s)+\eta\,2^{-|c|}\,I ,\qquad \tr\bigl(\rho E^\eta_c(s)\bigr)=e_\eta(\rho)(c,s).
\end{equation}
Model A multiplies every correlator by $1-\eta$. The outcome space $\{0,1\}^c$ includes outcomes that are impossible for
the ideal measurement (e.g.\ $000$ or $110$ for a basis); model~A gives each of them weight $\eta\,2^{-|c|}$, so on a
basis it is not the same as depolarising the three-outcome measurement (compare Proposition~\ref{prop:T95}). It should be distinguished from depolarisation of the projectors,
$\Pi\mapsto(1-\eta)\Pi+\eta I/3$, which for contextuality is equivalent to noise on the state and gives no threshold for
the state-independent Yu--Oh set; we use depolarisation only for the bases in Proposition~\ref{prop:T95}, as an
effect-level baseline for the incompatibility of the bases.

\paragraph{Interpretation of model A and an alternative.} In a detector picture, model~A says that with probability
$\eta$ the whole context fails and all its detectors click uniformly at random, independently of the state; the noise is
thus \emph{correlated} across the rays of a context. A natural alternative is \emph{independent} errors: each bit of
the ideal outcome is flipped independently with probability $\eta/2$ (model~F, Section~\ref{sec:flip}). Both models have
the same single-ray marginals, namely the noisy dichotomies below, but they differ on correlations: in Fourier terms,
model~A multiplies every correlator of a context by $1-\eta$, while model~F multiplies a $k$-body correlator by
$(1-\eta)^k$. We treat model~A as the main model because its thresholds are exactly the relative violations
(Corollary~\ref{cor:VSD}), and use model~F to show that the critical state is a property of the set rather than of the
noise model. We set
\[
  \etab=\min\{\eta\le1:\ e_\eta(\rho)\in\mathcal P\ \text{for every density matrix }\rho\in M_3(\C)\}.
\]
For any other scenario we write $\etab$ (or $\etab(\text{scenario})$) for the same all-state threshold, the least
$\eta$ from which every state is noncontextual. Unless stated otherwise, all thresholds in this paper refer to
model~A; the superscript in $\eta^{A,\mathrm{KS}}_{JM}$ only distinguishes it from its model-F analogue in
Remark~\ref{rem:flipjm}.

\paragraph{The threshold as a ratio.} All model-A thresholds of noncontextuality in this paper are computed by one
general statement, which holds for every finite scenario and every noise that mixes in a fixed noncontextual model,
not only for model~A (model~F and the loss model~D1 below are not of this form). For tables $y,e$
on the pairs $(c,s)$ write $\langle y,e\rangle=\sum_{c,s}y(c,s)e(c,s)$, and call $y$ \emph{dual feasible} if $y\ge0$
and $\sum_c y(c,g|_c)\ge1$ for every global assignment $g$; then $\langle y,e\rangle\ge1$ for every noncontextual $e$,
and these are the inequalities dual to the linear program for $\CF$ \cite{ABM2017}.
\begin{theorem}[noise threshold]\label{thm:ratio}
Let $e$ be an empirical model and $u$ a noncontextual one on the same finite scenario, and $e_\eta=(1-\eta)e+\eta u$.
(a)~The set of $\eta\in[0,1]$ with $e_\eta$ noncontextual is a closed interval $[\eta^*,1]$; in particular
$e_{\eta^*}$ is noncontextual. (b)~Assume that no dual feasible $y$ with $\langle y,u\rangle=1$ has
$\langle y,e\rangle<1$, and that the supremum $V$ of $0$ and of the ratios
$(1-\langle y,e\rangle)/(\langle y,u\rangle-1)$ over dual feasible $y$ with $\langle y,u\rangle>1$ is finite. Then
$\eta^*=V/(1+V)$. (c)~In particular, a
single dual feasible $y$ with $1-\langle y,e\rangle=V(\langle y,u\rangle-1)$, $\langle y,u\rangle>1$, $V\ge0$, together with a
noncontextual decomposition of $e_{V/(1+V)}$, certifies the exact threshold $V/(1+V)$. For a noncontextuality
inequality $\langle w,e\rangle\le B$ with $\langle w,u\rangle<B$ the corresponding ratio is
$V=(\langle w,e\rangle-B)/(B-\langle w,u\rangle)$. (d)~$\CF(e_\eta)\le(1-\eta)\CF(e)$ for $\eta\in[0,1]$.
\end{theorem}
The nondegeneracy condition in~(b) holds, e.g., when $u$ lies in the relative interior of $\mathcal P$ and $e$ in its
affine hull; it fails when $u$ is a vertex of $\mathcal P$ tight for an inequality violated by $e$, and then $e_\eta$ is
contextual for every $\eta<1$ (an example is the context-level loss of Section~\ref{sec:det}). For model~A and the
Yu--Oh scenario both assumptions of~(b) hold for every state: $u$ is the barycentre of all $q_g$, and the affine hull
of $\mathcal P$ is the space of normalised tables with context-independent single-ray marginals (a numerical rank
computation, outside Lean), which contains every $e(\rho)$ by Lemma~\ref{lem:marg}.
Parts (a), (b) and (d) use strong LP duality; (c) needs only weak duality and monotonicity in $\eta$, which follows
from convexity since $u$ is noncontextual (\leanid{NoiseRobustness.ncLevels_eq_Icc}, \leanid{NoiseRobustness.noisy_noncontextual_iff_of_isLUB},
\leanid{NoiseRobustness.sInf_ncLevels_eq}, \leanid{NoiseRobustness.one_mem_mix_iff_of_witness},
\leanid{NoiseRobustness.bellCover_ratio}, \leanid{NoiseRobustness.cf_noisy_le}). The formula is the standard white-noise
robustness of a relative violation $V$ \cite{Kleinmann2012,ABM2017}; what is new is only the general Lean form for an
arbitrary finite scenario and noncontextual noise. Every exact per-state entry of Table~\ref{tab:atlas} is a single-witness
instance of~(c): $(\langle y,e\rangle,\langle y,u\rangle)=(0,5/2)$ gives $2/5$ for the Mermin--Peres square at
$|00\rangle$, $(4/5,23/8)$ gives $8/83$ for Yu--Oh at $I/3$, and $(0,9/2)$ gives $2/9$ for CEG-18 at $I/4$; these three
are rederived in Lean from Theorem~\ref{thm:ratio} (\leanid{NoiseRobustness.mp_state00_threshold_eq_ratio},
\leanid{NoiseRobustness.yuOh_maxMixed_threshold_eq_ratio}, \leanid{NoiseRobustness.ceg_maxMixed_threshold_eq_ratio}). For
the critical Yu--Oh state $\psi$ the ratio is the state-dependent violation, so $\etab=V_{SD}/(1+V_{SD})$
(Corollary~\ref{cor:VSD}).

\paragraph{Dichotomies.} For each ray $x$ the noisy dichotomy is the two-outcome POVM
\[
  P^\eta_x=\bigl\{(1-\eta)\Pi_x+\tfrac\eta2 I,\ (1-\eta)(I-\Pi_x)+\tfrac\eta2 I\bigr\}.
\]
\begin{lemma}[marginals of model A]\label{lem:marg}
For every context $c$ and ray $x\in c$, $\sum_{s:\,s_x=1}E^\eta_c(s)=(1-\eta)\Pi_x+\tfrac\eta2I$.
\end{lemma}
\begin{proof}
$\sum_{s_x=1}B_c(s)=\Pi_x$ (for a pair, $B_c(1,1)=0$), and exactly $2^{|c|-1}$ outcomes have $s_x=1$.
\end{proof}
This coarse-graining statement is elementary and known in substance. In Lean,
\leanid{YuOhWindow.sum_ctxEffect_testBit} proves it for one context \lean{rayCtx x} chosen for each ray $x$, which is
the case used in the proofs (Corollary~\ref{cor:window}); for the other contexts the computation is the same but is not
formalised.

\paragraph{Two notions of joint measurability.}
\begin{definition}\label{def:jm}
Let $\{E_c\}_{c\in C}$ be a family of POVMs on $\C^3$ indexed by sets of rays, $E_c$ having outcomes $s\in\{0,1\}^c$.
\begin{enumerate}
\item The family is \emph{(standardly) jointly measurable} if there is a POVM $\{G_o\}$ on tuples $o=(o_c)_{c\in C}$
of outcomes whose marginals are the $E_c$ \cite{HKR2015,Guhne2023}. A ray shared by two contexts may receive different
values in $o$.
\item The family is \emph{KS-consistently jointly measurable} if there is a POVM $\{G_\lambda\}_{\lambda\in\{0,1\}^{13}}$
(one bit per ray, shared by all contexts containing it) with $E_c(s)=\sum_{\lambda:\ \lambda|_c=s}G_\lambda$.
\end{enumerate}
\end{definition}
The term in (2) is ours. It is joint measurability ``given the choice of context joints'' in the sense of
\cite{LSW2011,Kunjwal2014}: a single measurement of the global value assignments whose coarse-grainings are the
\emph{given} context measurements, as opposed to a joint measurement of the context POVMs as in (1), in which a ray
shared by two contexts may take different values.
KS-consistent joint measurability implies standard joint measurability, and for the dichotomies the two notions
coincide. A KS-consistent joint POVM for the contexts of model~A is the same as a noncontextual model of $e_\eta(\rho)$
that depends affinely on $\rho$; so it is a state-independent version of noncontextuality, which is strictly stronger
than ``$e_\eta(\rho)\in\mathcal P$ for every $\rho$'' (strictly, by Corollary~\ref{cor:window}). This notion is not the Spekkens-type notion of
\cite{TavakoliUola2020,Selby2023}. In Lean the POVMs are real symmetric $3\times3$ matrices; since all target effects
are real, taking real parts of a complex joint POVM shows that nothing is lost. The Lean predicates are
\lean{JointlyMeasurable} (bases), \lean{StdJM} and \lean{RayConsistentJM} (pairs), \lean{DichotomyJM} and
\lean{ContextsStdJM} (contexts).

\section{Case study: the Yu--Oh set under measurement noise}\label{sec:case}

\subsection{The maximally mixed state (recovered)}\label{sec:T85}

\begin{proposition}[recovered]\label{prop:T85}
For $\rho=I/3$ and $0\le\eta\le 8/83$, $\CF(e_\eta(I/3))=\tfrac15-\tfrac{83}{40}\eta$; in particular $\CF(e_\eta(I/3))>0$ iff
$\eta<8/83$.
\end{proposition}
The proof is a dual certificate whose validity on all $8192$ global assignments is checked by \lean{decide +kernel}
(\leanid{MeasurementNoise.yuOh_measNoise_ncf_isGreatest}, \leanid{MeasurementNoise.yuOh_measNoise_cf_pos_iff}).
The threshold is not new: since the Yu--Oh set is state-independent and symmetric, the relevant inequality at $I/3$
is the optimal state-independent one, and $8/83=V_{SI}/(1+V_{SI})$ with $V_{SI}=8/75$, the optimal state-independent
relative violation computed by Kleinmann et al.\ \cite{Kleinmann2012}. At $\eta=0$ we recover $\CF(I/3)=1/5$
\cite[Thm.~20]{Postanovsky2026CF}.

\paragraph{Bell scenarios.} Gonzales-Ureta et al.\ \cite{GPC2023} construct Bell inequalities from
state-independent contextuality sets and give the critical visibilities $0.7917$ and $0.8169$ of the isotropic
two-qutrit and two-ququart states for the Bell scenarios with the ray dichotomies of the Yu--Oh set and of CEG-18 on
both sides. Their exact values are $19/24$ and $223/273\approx0.816850$ (the second is reported as $0.8169$ in
\cite{GPC2023}); the exact local models and integer Bell inequalities that show this are ours (scripts in
\texttt{bell/}, outside Lean).

\subsection{All states: the exact threshold}\label{sec:T98}

\begin{theorem}\label{thm:T98}
Let $0\le\eta\le1$. Then $e_\eta(\rho)\in\mathcal P$ for every density matrix $\rho\in M_3(\C)$ if and only if
$\eta\ge 3\sqrt{33}-17\approx0.233688$. Thus $\etab=3\sqrt{33}-17$.
\end{theorem}

\begin{proof}[Outline]
\emph{Lower side.} For $\eta<3\sqrt{33}-17$ vertices of the dual polytope give noncontextuality inequalities violated
by $e_\eta(\rho)$ for some state (the critical state $\psi$ is identified in Corollary~\ref{cor:VSD}); their validity on the $2^{13}$ assignments is checked by \lean{decide +kernel}
(\leanid{NoiseThresholds.yuOh_measNoise_b_pos_of_lt}).
\emph{Upper side.} (1)~All rays are real, so $e(\rho)$ depends only on $\operatorname{Re}\rho$, a convex combination of
real pure states (\leanid{YuOhNoiseSharp.densityProb_eq_convex}; spectral theorem for real symmetric matrices in
Mathlib); as $\mathcal P$ is convex it suffices to treat real unit vectors $v$. (2)~The octahedral group $B_3$ acts on
rays, contexts and outcomes; it reduces $v$ to the chamber $v_0\ge v_1\ge v_2\ge0$. (3)~On a simplicial cone spanned by
$u_1,u_2,u_3$ with $\langle u_i,u_j\rangle>0$ the projector $vv^{\mathsf T}/|v|^2$ is a convex combination of fixed
matrices $Q_{ij}$ with weights quadratic in $v$, so noncontextual decompositions at the generators of a cone
propagate to the whole cone. (4)~The critical direction $V=(2,2,\sqrt{33}-5)$ lies on the edge $v_0=v_1$ of the
chamber and must be a vertex of the cover: rational certificates cannot close around it. The chamber is covered by
a fan of six cones, three with apex $V$; the proof uses 16 rational certificates at $\eta'=146/625$ together with
monotonicity in $\eta$, and 4 certificates with weights $(a+b\sqrt{33})/d$ at $\eta=3\sqrt{33}-17$, each marginal
equality in $\Q(\sqrt{33})$ being split into two integer identities checked by the kernel.
Lean: \leanid{YuOhNoiseExact.yuOh_measNoise_threshold_isLeast} (the set of admissible $\eta$ has least element
$3\sqrt{33}-17$), \leanid{YuOhNoiseExact.yuOh_measNoise_threshold_exact},
\leanid{YuOhNoiseExact.yuOh_measNoise_noncontextual_exact}.
\end{proof}

The earlier library results give $\etab\in[3\sqrt{33}-17,\,2337/10000]$ (\leanid{YuOhNoiseSharp.yuOh_measNoise_threshold_bounds_sharp})
and $\eta\ge1/4\Rightarrow$ every real state noncontextual (\leanid{YuOhNoise.yuOh_measNoise_noncontextual_of_quarter_le});
Theorem~\ref{thm:T98} closes the gap of $1.2\cdot10^{-5}$.

\paragraph{State-dependent violation.} For a real function $y$ on the pairs $(c,s)$ let
$\kappa(y)=\max_g y\cdot q_g$ and $T_y=\sum_{c,s}y(c,s)B_c(s)$, so that $y\cdot e(\rho)=\tr(\rho T_y)$. We calibrate
inequalities by the pure noise of model A, i.e.\ we require $y\cdot u=0$ (the uniform distribution on local outcomes,
not the maximally mixed state), and normalise $\kappa(y)=1$ or, equivalently for the suprema below, $\kappa(y)\le1$. The relative violation of $y$ in $\rho$ is
$\tr(\rho T_y)-1$ \cite{Kleinmann2012}; we set
\[
  V_{SD}=\sup_{y,\rho}\bigl(\tr(\rho T_y)-1\bigr)=\sup_y\lambda_{\max}(T_y)-1,\qquad
  V_{SI}=\sup_y\lambda_{\min}(T_y)-1 ,
\]
over $y$ with $y\cdot u=0$, $\kappa(y)=1$. In this normalisation $V_{SI}=8/75$, the value of \cite{Kleinmann2012}
for the Yu--Oh contexts of size up to three (there the inequality is normalised by $T_y=I$ and the violation is the
inverse noncontextual bound minus one); consistently, $8/83=V_{SI}/(1+V_{SI})$ in Proposition~\ref{prop:T85}.

\begin{corollary}[of Theorem~\ref{thm:T98}]\label{cor:VSD}
$V_{SD}=(\sqrt{33}-3)/9\approx0.305$. The supremum is attained by the inequality $y^*$ (28 non-zero coefficients in
$\tfrac16\Z$) with
\[
  T_{y^*}=T^*=\frac19\begin{pmatrix}7&4&2\\4&7&2\\2&2&1\end{pmatrix},\qquad
  \lambda_{\max}(T^*)=\frac{6+\sqrt{33}}9,
\]
on the state $\psi\propto(1,1,(\sqrt{33}-5)/2)$. Equivalently, $\etab=V_{SD}/(1+V_{SD})$,
the state-dependent analogue of $8/83=V_{SI}/(1+V_{SI})$. In particular, for $\eta<\etab$ the state $\psi$ is
contextual under model~A, since $(1-\eta)\,\lambda_{\max}(T^*)>1=\kappa(y^*)$.
\end{corollary}
\begin{proof}
``$\le$'': let $y\cdot u=0$, $\kappa(y)=1$ and let $\rho$ be a state. By Theorem~\ref{thm:T98},
$e_{\etab}(\rho)\in\mathcal P$, hence $y\cdot e_{\etab}(\rho)\le\kappa(y)=1$; by linearity
$y\cdot e_{\etab}(\rho)=(1-\etab)\tr(\rho T_y)$. So $\tr(\rho T_y)\le 1/(1-\etab)=(18+3\sqrt{33})/27=(6+\sqrt{33})/9$.
``$\ge$'': $y^*\cdot u=0$ and $\max_g y^*\cdot q_g=1$ exactly (a finite check over $2^{13}$ assignments, 2560 of them
tight); the characteristic polynomial of $T^*$ is $-(3\lambda-1)(27\lambda^2-36\lambda+1)/81$, so the spectrum is
$\{(6-\sqrt{33})/9,\,1/3,\,(6+\sqrt{33})/9\}$, with top eigenvector $((5+\sqrt{33})/4,(5+\sqrt{33})/4,1)\propto\psi$.
Finally $V_{SD}/(1+V_{SD})=(\sqrt{33}-3)/(6+\sqrt{33})=3\sqrt{33}-17$.
\end{proof}
\noindent\emph{Lean status.} Both directions of Corollary~\ref{cor:VSD} are proved in Lean, in the module
\texttt{YuOhStateDependent} (see Section~\ref{sec:lean}): \leanid{YuOhStateDependent.yuOh_stateDependent_violation_isGreatest} states that
$(\sqrt{33}-3)/9$ is the greatest value of $\tr(\rho T_y)-1$ over all density matrices $\rho\in M_3(\C)$ and all $y$ with
$y\cdot u=0$ and $\kappa(y)\le1$; ``$\ge$'' is \leanid{YuOhStateDependent.yuOh_stateDependent_witness} (the bound
$\kappa(y^*)\le1$ by \lean{decide +kernel} over the $2^{13}$ assignments, with a tight assignment), and ``$\le$'' is
\leanid{YuOhStateDependent.yuOh_stateDependent_value_le}, which uses Theorem~\ref{thm:T98} and linearity only. In terms of
the rays, $T^*=\tfrac43\sum_{x\in S}\Pi_x-\tfrac53I$ for a set $S$ of five rays, i.e.\ $T^*=(5I-2M^*)/3$, where
$M^*=5I-2\sum_{x\in S}\Pi_x$ is one of the dual vertices used for the lower side of Theorem~\ref{thm:T98}: the optimal
state-dependent inequality is an affine image of a known vertex.
More generally, by Theorem~\ref{thm:ratio} $\min\{\eta: e_\eta(\rho)\in\mathcal P\}=V(\rho)/(1+V(\rho))$
with $V(\rho)=\max\{0,\sup_y\tr(\rho T_y)-1\}$ (in the normalisation above; the assumptions of
Theorem~\ref{thm:ratio}(b) hold for model~A); we do not need this for Yu--Oh. Numerically, the optimum of this LP at $\psi$ and a
multi-start search over states agree with $(6+\sqrt{33})/9$ to $10^{-13}$.

\begin{remark*}[the optimal witness is a pentagon inequality]
Let $C=(v_1,\dots,v_n)$, $n$ odd, be a cycle in the orthogonality graph whose edges each lie in exactly one context,
and let $y_C(c,s)$ be the number of edges $v_iv_{i+1}$ of $C$ contained in $c$ with $s_{v_i}=s_{v_{i+1}}$. Since an odd cycle has no proper
two-colouring, $y_C\cdot q_g\ge1$ for every global assignment $g$, while $y_C\cdot e(\rho)=n-2\tr(\rho S_C)$ with
$S_C=\sum_{i}\Pi_{v_i}$ and $y_C\cdot u=n/2$. Evaluating at a top eigenvector of $S_C$ gives
$\etab\ge(4\mu_C-2n+2)/(4\mu_C-n)$, $\mu_C=\lambda_{\max}(S_C)$. The set $S$ of Corollary~\ref{cor:VSD} is the
pentagon $C$: $(1,0,0)$, $(0,1,0)$, $(1,0,1)$, $(1,1,-1)$, $(0,1,1)$ (in this cyclic order); the dual vertex with
$T=M^*$ used for the lower side of Theorem~\ref{thm:T98} (\leanid{NoiseThresholds.yStar}) is exactly $y_C$, and $y^*$
is its affine image. Here
$\det(xI-S_C)=(2x-3)(6x^2-21x+17)/12$, so $\mu_C=(21+\sqrt{33})/12$ and the bound equals $3\sqrt{33}-17$: the
quadratic irrationality of Theorem~\ref{thm:T98} is that of the characteristic polynomial of this pentagon. The
inequality $\sum_i\langle\Pi_{v_i}\rangle\le(n-1)/2$ behind $y_C$ is the independence-number bound of the
orthogonality graph \cite{CSW14}, and evaluating such a sum of projectors through its spectrum is also used in
\cite{KK2012} (for a nine-ray graph built from two pentagons). Up to a
signed permutation of coordinates the same pentagon lies in other state-independent contextuality sets in $\C^3$;
for a $16$-ray set with integer coordinates the all-state threshold is again exactly $3\sqrt{33}-17$ (exact
certificates for both sides: \texttt{pentagon/z16\_eta\_b\_exact.py}), whereas a set
containing a stronger pentagon has a larger threshold, e.g.\ at least $(6\sqrt{145}-62)/43\approx0.2384$ for one of
the $17$-ray sets. The pentagon identities are checked exactly by \texttt{pentagon/pentagon\_exact.py}; thresholds of
other sets are recorded in the code archive.
\end{remark*}

\subsection{The full noise profile}\label{sec:beta}

Let $b(\eta)=\sup_\rho\CF(e_\eta(\rho))$, the supremum over all density matrices $\rho\in M_3(\C)$. Theorem~\ref{thm:T98}
determines where $b$ vanishes; the next theorem determines $b$ everywhere.

\begin{theorem}\label{thm:beta}
For every $\eta\in[0,1]$,
\[
  b(\eta)=\max\Bigl\{0,\ \frac23-\frac{19}{6}\eta,\ \frac{\sqrt{33}-3}{6}-\frac{6+\sqrt{33}}{6}\eta\Bigr\}.
\]
The two non-trivial lines cross at $\eta_1=(29-3\sqrt{33})/68\approx0.17303$, where $b(\eta_1)\approx0.11873$, and
$b(\eta)=0$ exactly for $\eta\ge3\sqrt{33}-17$. The supremum is attained: by $(1,1,0)/\sqrt2$ for $\eta\le\eta_1$ and
by the critical state $\psi$ of Corollary~\ref{cor:VSD} for $\eta_1\le\eta\le3\sqrt{33}-17$.
\end{theorem}
\begin{proof}[Outline]
\emph{Lower bound.} On the two states named, dual certificates give $\CF$ at least the corresponding line
(\leanid{NoiseThresholds.yuOh_measNoise_cf_ge_zero} for $(1,1,0)/\sqrt2$,
\leanid{NoiseThresholds.yuOh_measNoise_cf_ge_tStar} for $\psi$); at $\eta=0$,
$b(0)=2/3$ is the maximum of \cite[Thm.~20]{Postanovsky2026CF}. \emph{Upper bound.} For fixed $\rho$, noncontextual
decompositions at two noise levels can be mixed (convexity in $\eta$), so it suffices to bound $\CF$ uniformly at
$\eta=0$ and at the two kinks $\eta_1$ and $3\sqrt{33}-17$. The second kink is Theorem~\ref{thm:T98}. At $\eta_1$ (irrational) the chamber cover of
Theorem~\ref{thm:T98} is reused, with 20 point certificates of noncontextual weight at least $1-b(\eta_1)$: 14 with
rational weights and 6 tight ones, exact in $\Q(\sqrt{33})$. Lean:
\leanid{YuOhNoiseProfile.yuOh_b_isLeast} ($b(\eta)$ is the least uniform upper bound on $\CF$ over all states),
\leanid{YuOhNoiseProfile.yuOh_b_eq}, \leanid{YuOhNoiseProfile.kinkOne}, \leanid{YuOhNoiseProfile.yuOh_b_ge},
\leanid{YuOhNoiseProfile.bFormula_kink_eq}.
\end{proof}

\begin{remark}[an anomaly of robustness]\label{rem:anomaly}
The noiseless maximum $b(0)=2/3$ is attained by $(1,1,0)/\sqrt2$, but for $\eta>\eta_1$ the supremum is carried by
$\psi$: the most contextual noiseless state is not the most noise-robust one. This is reminiscent of the anomalies of
nonlocality \cite{ADGL2002,MethotScarani2007}, where different measures of nonlocality are maximised by different
states; here the two measures are the noiseless contextual fraction and the noise threshold, and the noise acts on the
measurements rather than on the state. For KCBS no such anomaly occurs: under model~A the contextual fraction is
$\max(0,\,2S-4-\eta(2S-5/2))$ in terms of the KCBS value $S$ of the state, a non-decreasing function of $S$ for every
$\eta\in[0,1]$ (\leanid{NoiseThresholds.kcbs_measNoise_cf_eq}, and the monotonicity itself is
\leanid{NoiseRobustness.kcbs_measNoise_cf_mono}), so the most contextual KCBS state is also the most robust one; the
anomaly for Yu--Oh arises because two different
inequalities are active. Precisely (Lean): for every $\eta\in[0,1]$,
$\CF(e_\eta((1,1,0)/\sqrt2))=\max(0,\,2/3-19\eta/6)$, so this state becomes noncontextual already at
$\eta=4/19\approx0.2105$ (an explicit decomposition into 25 global assignments with weights in $\tfrac1{76}\Z$), while
$\psi$ remains contextual for all $\eta<3\sqrt{33}-17$; at $\eta=4/19$ one has $\CF(e_{4/19}(\psi))=b(4/19)\approx0.0453$
(\leanid{YuOhNoiseAnomaly.yuOh_edgeState_cf_eq}, \leanid{YuOhNoiseAnomaly.yuOh_noise_anomaly},
\leanid{YuOhNoiseAnomaly.yuOh_psi_cf_eq_at}). That the two states of Theorem~\ref{thm:beta} are the only maximisers up
to symmetry is numerical (a scan of 5001 states at $\eta_1$).
\end{remark}

\subsection{A second noise model: independent bit flips}\label{sec:flip}

In model~F each bit of the ideal outcome of a context is flipped independently with probability $\eta/2$, i.e.\ the
ideal model $e(\rho)$ is post-processed by the product channel with kernel $(\eta/2)^{d}(1-\eta/2)^{n-d}$, $d$ the
Hamming distance and $n=|c|$. Its single-ray marginals are the noisy dichotomies $P^\eta_x$ of
Section~\ref{sec:setting}, as for model~A. Let $\eta^F_b$ be the all-state threshold of model~F.

\begin{proposition}\label{prop:flip}
(a) For the inequality $y^*$ of Corollary~\ref{cor:VSD} and every $\rho$, the value on the model-F statistics is
$(1-\eta)^2\tr(\rho T^*)$. Hence $\psi$ is contextual under model~F whenever $(1-\eta)^2>18-3\sqrt{33}$. Conversely,
every state $\rho\in M_3(\C)$ is noncontextual under model~F for $1-\sqrt{18-3\sqrt{33}}\le\eta\le1$. Thus
\[
  \eta^F_b=1-\sqrt{18-3\sqrt{33}}\approx0.1246075,\qquad (1-\eta^F_b)^2=1-\etab .
\]
(b) At $\rho=I/3$, model~F is contextual whenever $9\eta^3-47\eta^2+81\eta<4$, and noncontextual at $\eta=509/10000$.
(c) The sixteen noisy contexts of model~F are not jointly measurable for $\eta<\eta_0$ (Proposition~\ref{prop:T100}).
In particular, for $\eta^F_b\le\eta<\eta_0$ every state is noncontextual under model~F while these contexts are
incompatible.
\end{proposition}
Part~(a) holds because the one- and three-body parts of $y^*$ cancel after summation over contexts, so only two-body
correlators remain (Lean: \leanid{YuOhFlipNoise.yWit_flip_value}, \leanid{YuOhFlipNoise.yuOh_flip_psi_contextual_of_lt}).
This is an instance of a standard Fourier fact, also proved in Lean for the Yu--Oh contexts: the flip channel
multiplies every $k$-body correlator (Walsh character on $k$ bits of a context) by $(1-\eta)^k$, so an inequality built
from $k$-body correlators only is multiplied by $(1-\eta)^k$ (\leanid{NoiseRobustness.flip_value_walsh},
\leanid{NoiseRobustness.flip_value_homogeneous}). On normalised non-signalling tables $y^*$ agrees with such an
inequality with $k=2$ (checked symbolically, outside Lean), whence the factor $(1-\eta)^2$; the factor itself is
proved in Lean directly (\leanid{YuOhFlipNoise.yWit_flip_value}).
The converse in~(a) adapts the fan of Theorem~\ref{thm:T98} to model~F. The $B_3$ symmetry permutes the bits of each
context and so commutes with the flip kernel, and convexity and the reduction to real states are as for model~A.
Monotonicity in~$\eta$ follows from the composition law of flip channels, $1-\eta=(1-\eta')(1-\theta)$, applied to a
noncontextual model by flipping the value of each ray independently (\leanid{YuOhFlipSharp.yuOh_flip_noncontextual_of_le}).
Around the critical direction $V$ the chamber is covered by four cones with apex $V$ and further generators $w$ among
$(1,1,0)$, $(4,3,1)$, $(3,2,1)$, $(2,1,1)$, $(1,1,1)$; the five points $q(V,w)$ on the rays from $V$ towards these $w$
at which the model-F statistics touch the hyperplane of $y^*$ carry exact noncontextual decompositions at
$\eta=1-\sqrt{18-3\sqrt{33}}$, with weights in the quartic field $\Q(\sqrt{33},\tau)$, $\tau=\sqrt{18-3\sqrt{33}}$; each
marginal identity is split into four integer identities. The rest of the chamber is covered by 16 rational cones with
45 rational point certificates at $\eta=3/25$, lifted by monotonicity
(\leanid{YuOhFlipExact.yuOh_flip_threshold_exact}, \leanid{YuOhFlipExact.yuOh_flip_noncontextual_density_of_exact_le}).
An earlier, independent rational certificate (32 cones, 89 point certificates at $\eta=1247/10000$) gives the upper
bound $\eta^F_b\le1247/10000$ (\leanid{YuOhFlipSharp.yuOh_flip_threshold_bounds}).
(b) is a rational dual certificate and an explicit decomposition with 41 assignments
(\leanid{YuOhFlipNoise.yuOh_flip_mixed_contextual_of_cubic_lt}, \leanid{YuOhFlipNoise.yuOh_flip_mixed_noncontextual});
(c) follows as in Corollary~\ref{cor:window}, since the marginals are the same
(\leanid{YuOhFlipNoise.sum_flipEffect_testBit}, \leanid{YuOhFlipNoise.not_flipContextsStdJM_of_lt}); together with
\leanid{YuOhFlipExact.yuOh_flip_noncontextual_density_of_exact_le} this gives the window $[\eta^F_b,\eta_0)$, and the
rational version on $[1247/10000,\eta_0)$ is \leanid{YuOhFlipSharp.yuOh_flip_window}.

\begin{remark}[numerical]\label{rem:flip}
At $I/3$ the model-F threshold is the real root $\approx0.050870$ of $9\eta^3-47\eta^2+81\eta=4$ (numerical dual
optimum; Lean gives the bracket $[\text{root},\,509/10000]$). Proposition~\ref{prop:flip}(b) is the model-F analogue of
$8/83$; for flip-error thresholds of optimal state-independent inequalities on the Yu--Oh rays see
\cite{WangXuWang2026,WXWdata}.
\end{remark}
The same state $\psi$ and the same inequality $y^*$ are critical in both models, the two thresholds are related exactly
by $(1-\eta^F_b)^2=1-\etab$, and the window between noncontextuality and incompatibility persists for model~F (on
$[\eta^F_b,\eta_0)$, Proposition~\ref{prop:flip}(c)).
This answers the question whether the
threshold is an artefact of the white-noise model: its position depends on the model, the critical state does not.

\begin{remark*}[KCBS under model~F]
The same law holds for KCBS: the all-state threshold of model~F is $\eta^F_b=1-\sqrt{(15+12\sqrt5)/55}\approx0.127878$,
i.e.\ $(1-\eta^F_b)^2=1-\eta^A_b$ with the model-A threshold $\eta^A_b=(40-12\sqrt5)/55$ of Table~\ref{tab:atlas}. This
follows directly from Theorem~1 of \cite{AQBCC13}: the nontrivial facets of the $n$-cycle polytope contain only
two-body correlators, which model~A multiplies by $1-\eta$ and model~F by $(1-\eta)^2$ (exact check outside Lean:
\texttt{kcbs\_flip/kcbs.F.allstates.eta\_exact.py}).
\end{remark*}

\begin{remark}[joint measurability under model~F]\label{rem:flipjm}
The identity $(1-\eta^F)^2=1-\eta^A$ does not extend to the joint-measurability thresholds of the sixteen contexts.
Under model~F, standard joint measurability requires $\eta\ge4346717/10^7\approx0.43467$ and KS-consistent joint
measurability requires $\eta\ge4804905/10^7\approx0.48049$ (integer dual witnesses; \leanid{YuOhFlipJM.etaFc_le_of_flipContextsStdJM},
\leanid{YuOhFlipJM.etaFKS_le_of_flipContextsKSJM}); numerically $\eta^F_c\approx0.46649$ and
$\eta^{F,\mathrm{KS}}_{JM}\approx0.480491$. Together with the upper bounds of Propositions~\ref{prop:T105} and~\ref{prop:etaA},
Lean gives $(1-\eta^F_c)^2<1-\etac$ and $(1-\eta^{F,\mathrm{KS}}_{JM})^2<1-\eta^{A,\mathrm{KS}}_{JM}$
(\leanid{YuOhFlipJM.flip_sq_lt_of_flipContextsStdJM}, \leanid{YuOhFlipJM.flip_sq_lt_of_flipContextsKSJM}); numerically
$0.285$ against $0.494$ and $0.270$ against $0.452$. The reason is that the one-ray marginals of the contexts coincide
in models A and F (Proposition~\ref{prop:flip}(c)), and incompatibility of the dichotomies alone already forces
$\eta\ge\etaP\approx0.404$ in both models, above the values $\approx0.297$ and $\approx0.327$ that the identity would
predict. The joint-measurability thresholds are thus governed by the one-body (marginal) part of the operator
witnesses, which bit flips damp only linearly, whereas the state threshold is governed by the purely two-body witness~$y^*$.
\end{remark}

\subsection{Inefficient detectors}\label{sec:det}

Default outcomes for undetected events are the standard way to avoid the fair-sampling assumption in Bell tests
\cite{GargMermin1987,Eberhard1993}; for Kochen--Specker tests with imperfect detection see
\cite{Larsson2002,XiangHong2013} and, for a framework without the assumption of context-independent marginals,
\cite{KDL2015}.
In model~D1 each bit of the ideal outcome of a context is recorded correctly with probability $\zeta$, the efficiency
($\zeta=1$ is the ideal case; in Lean the variable is called $\eta$), and otherwise, independently for each bit,
replaced by a fixed default value $d_x\in\{\text{click},\text{no click}\}$ that depends only on the ray $x$ and not on
the context; context-dependent defaults would not preserve $\mathcal P$. This is a local classical post-processing of
each ray, so it maps noncontextual models to noncontextual models, and the polytope $\mathcal P$ of the $2^{13}$ global
assignments remains the correct null hypothesis.
Model~D1 describes independent losses of the individual dichotomic measurements $\Pi_x$, as in implementations that
measure the rays of a context sequentially \cite{Zhang2013}. If instead a loss affects the whole context (a single
photon lost before detection), the recorded statistics are $\zeta e+(1-\zeta)q_d$ with the deterministic
noncontextual model $q_d$ of the defaults; then Theorem~\ref{thm:ratio} applies with $u=q_d$, and choosing $d$ tight
for a violated inequality detects contextuality for every $\zeta>0$ (the nondegeneracy condition of
Theorem~\ref{thm:ratio}(b) fails; this is an elementary observation, not a Lean theorem). The threshold below is
therefore specific to independent losses.
Consider the five rays $a_1=(1,-1,0)$, $a_2=(1,1,0)$, $a_3=(-1,1,1)$, $a_4=(1,0,1)$, $a_5=(1,1,-1)$; consecutive rays
of the cycle $a_1a_2a_3a_4a_5a_1$ are orthogonal, so it is a pentagon in the orthogonality graph (the edge $a_1a_2$
lies in the basis $B_3$, the other four edges are face--body pairs). Since an odd cycle has no proper
two-colouring, every global assignment gives equal values to the two ends of at least one edge, so
$\sum_{\text{edges }ij}P(b_i=b_j)\ge1$ is a noncontextuality inequality (the odd-cycle inequality
\cite{KCBS08,AQBCC13} in correlation form, here as a subgraph of the Yu--Oh graph).

\begin{proposition}\label{prop:det}
Let the defaults be ``click'' on $a_2,a_4,a_5$ and ``no click'' on all other rays, and let
$\psi_E\propto(1,\,3-\sqrt6,\,2\sqrt6-5)$ (E for efficiency). Under model~D1 the left-hand side of the pentagon inequality in $\psi_E$ equals
\[
  1-\tfrac{4}{13}\,\zeta\bigl(2\zeta-(4-\sqrt6)\bigr),
\]
so $\psi_E$ is contextual for every efficiency $\zeta\in((4-\sqrt6)/2,1]$, $(4-\sqrt6)/2\approx0.77526$.
\end{proposition}
The covering property is a kernel check over the $2^{13}$ assignments, and the value is computed for a general state
in terms of its five ray probabilities (\leanid{YuOhDetectorNoise.pentagon_cover},
\leanid{YuOhDetectorNoise.yPent_det_value}, \leanid{YuOhDetectorNoise.yPent_det_value_psiE},
\leanid{YuOhDetectorNoise.yuOh_det_psiE_contextual_of_gt}). The efficiency $(4-\sqrt6)/2$ is optimal over all
states and all choices of defaults (Proposition~\ref{prop:detall} below; in version~1 this was supported only by a
numerical search). For the regular KCBS pentagon with its optimal state and the best defaults the same kind of witness needs
$\zeta>0.8598$ (numerical), so the asymmetric pentagon inside the Yu--Oh graph is more favourable than the regular
one; we did not optimise over all realisations of the pentagon. Wang, Xu and Wang \cite{WangXuWang2026} treat
detector inefficiency for state-independent inequalities on the correlators of complete contexts. In the code
deposited with their paper \cite{WXWdata} the noisy observable of a context with efficiency $\zeta$ and default signs $s$
is sequential, $\zeta^3ABC+\zeta^2(1-\zeta)AB\,s_C+\zeta(1-\zeta)A\,s_Bs_C+(1-\zeta)s_As_Bs_C$, so a missed detection
also replaces the later outcomes of the context by defaults, and the marginal of a ray depends on its position in the
context. The thresholds listed in the deposited data for individual inequalities with their best defaults, about
$0.898$--$0.917$ without and from $0.9474$ with their correction for this context dependence (``disturbance''),
therefore refer to a different noise map and to a test restricted to context correlators, and do not contradict
Proposition~\ref{prop:detSI}, which concerns independent losses with context-independent marginals and the full
statistics.

\paragraph{State-independent tests.} Write $e_{\zeta,d}(\rho)$ for the statistics of model~D1 with efficiency $\zeta$
and defaults $d\in\{\text{click},\text{no click}\}^{13}$, and let $\zeta_{SI}(d)$ be the infimum of the efficiencies
$\zeta$ for which $e_{\zeta,d}(\rho)\notin\mathcal P$ for every state $\rho$ (arbitrary inequalities on the full
statistics are allowed, and a priori the inequality may depend on $\rho$).

\begin{proposition}\label{prop:detSI}
Let $\zeta^*=(13+\sqrt{1033})/48\approx0.9404233$, the positive root of the irreducible polynomial $24\zeta^2-13\zeta-9$,
and let $d^*$ be the defaults ``click'' on the four body rays $(\pm1,\pm1,1)$ and ``no click'' on the other nine rays.
\begin{enumerate}
\item[(a)] For $d^*$ and every $\zeta\in(\zeta^*,1]$ every state is contextual under model~D1, and one inequality,
independent of the state, detects this.
\item[(b)] For $d^*$ and every $\zeta\le\zeta^*$ the maximally mixed state $I/3$ is noncontextual.
\item[(c)] For every other choice of defaults $d\ne d^*$ and every $\zeta\le 0.9404283$ some state is noncontextual.
\end{enumerate}
Hence $\min_d\zeta_{SI}(d)=\zeta^*$ over all $2^{13}$ choices of defaults, the minimum is attained only at $d^*$, and a
state-independent test exists exactly for the efficiencies $\zeta>\zeta^*$.
\end{proposition}
\begin{proof}[Proof (exact certificates, outside Lean)]
The body rays are exactly the rays that lie in no basis, so $d^*$ is invariant under the octahedral group.
(a)~A rational dual witness $y\ge0$ with 44 non-zero coefficients, symmetrised under the octahedral group, satisfies
$y\cdot q_g\ge1$ for all $2^{13}$ global assignments $g$, hence $y\cdot e\ge1$ on $\mathcal P$, and identically in
$\zeta$ and in $\rho$ with $\tr\rho=1$
\[
  y\cdot e_{\zeta,d^*}(\rho)=1-\tfrac{1}{10}\,\bigl(24\zeta^2-13\zeta-9\bigr);
\]
the value does not depend on the state and is below~$1$ exactly for $\zeta>\zeta^*$ (the other root is negative).
(b)~An explicit decomposition $e_{\zeta^*,d^*}(I/3)=\sum_g w_g q_g$ with $24$ non-zero weights $w_g\ge0$ in
$\Q(\sqrt{1033})$. (c)~The octahedral group acts on the $2^{13}$ choices of defaults with $552$ orbits. For a
representative $d$ of each of the $551$ orbits other than $\{d^*\}$ we give a rational state $\rho_d\succeq0$ ($I/3$ in
$511$ cases; in $40$ cases a state found by semidefinite programming and rounded) and rational weights $w\ge0$ with
$e_{\zeta_r,d}(\rho_d)=\sum_g w_g q_g$ at $\zeta_r=9404283/10^7$; for these $40$ classes $I/3$ is not the least robust
state. Finally, model~D1 composes bitwise as $D_1(a)\circ D_1(b)=D_1(ab)$, so for $\zeta\le\zeta'$ the statistics
$e_{\zeta,d}(\rho)$ arise from $e_{\zeta',d}(\rho)$ by a local post-processing, which preserves $\mathcal P$;
noncontextuality at $\zeta^*$ and at $\zeta_r$ therefore extends to all smaller efficiencies. All checks, including the
orbit decomposition and the composition law, are carried out in exact rational and $\Q(\sqrt{1033})$ arithmetic by the
script \texttt{yuoh\_d1\_si\_exact.py} (about 10\,s).
\end{proof}
For comparison, the defaults ``click'' on the six face rays, the best ones found in version~1 of this paper, give the
state-independent threshold $(-17+\sqrt{1153})/18\approx0.941992$, the positive root of $9\zeta^2+17\zeta-24$, instead of
the value $\approx0.942$ stated there. The upper side is exact: a group-symmetrised rational dual witness gives
$y\cdot e_{\zeta,d}(\rho)-1=-\zeta(9\zeta^2+17\zeta-24)/10$ for every state; the lower side (noncontextuality of $I/3$
below this value) is numerical (linear programming).

\paragraph{All states and all defaults.} The pentagon test of Proposition~\ref{prop:det} is optimal.
\begin{proposition}\label{prop:detall}
Let $\zeta_0=(4-\sqrt6)/2\approx0.7752551$, the root of $2\zeta^2-8\zeta+5$ in $[0,1]$. Under model~D1, for every choice
of defaults $d\in\{\text{click},\text{no click}\}^{13}$, every state $\rho\in M_3(\C)$ and every efficiency
$\zeta\le\zeta_0$, the statistics $e_{\zeta,d}(\rho)$ are noncontextual. Together with Proposition~\ref{prop:det}:
some state is contextual under model~D1 for some choice of defaults if and only if $\zeta>\zeta_0$.
\end{proposition}
\begin{proof}[Proof (exact certificate, outside Lean)]
Contextuality for $\zeta>\zeta_0$ is Proposition~\ref{prop:det} (Lean). For the converse, the effects are real, so,
as in Theorem~\ref{thm:T98}, it suffices to treat real pure states $\psi\psi^{\mathsf T}$, $\psi$ in the upper
hemisphere; the $48$ signed permutations of the coordinates preserve rays and contexts and reduce the $2^{13}$ choices
of defaults to $552$ classes (as in Proposition~\ref{prop:detSI}); and by the composition law of model~D1,
noncontextuality at $\zeta_0$ extends to all smaller efficiencies. For each class the hemisphere is covered by
simplicial cones $\operatorname{cone}(v_1,v_2,v_3)$. For $\psi=\sum_i\lambda_iv_i$, $\lambda_i\ge0$, the matrix
$\psi\psi^{\mathsf T}$ is a nonnegative combination of the six generators $\operatorname{sym}(v_iv_j^{\mathsf T})$ of the
leaf cone, and it suffices to write the statistics of each generator exactly as a nonnegative combination of the
$q_g$; the combined weights then sum to $\tr\psi\psi^{\mathsf T}=1$ (unlike Proposition~\ref{prop:mpall}, no
normalisation by the traces of the generators is used). The base mesh cuts the octants by the $25$ planes $r^\perp$, $r$ one of the $13$ rays
or one of the $12$ vectors completing an orthogonal pair to a basis ($168$ faces, $528$ fan triangles). For $376$
classes the cover closes, after bisection, already at the rational efficiency $7753/10^4>\zeta_0$. The other $176$
classes ($3344$ of the $8192$ choices of defaults) have threshold exactly $\zeta_0$; their critical directions are
images of $\psi_E$ under the signed permutations, and around them the cover uses fans of cones with apex at the
critical direction, with decompositions exact over $\Q(\sqrt6)$ at $\zeta_0$. In total the covers have $315018$
leaves and $660440$ exact decompositions. The script \texttt{d1\_allstates/yuoh.D1.allstates.zeta\_exact.py} checks
the class decomposition, the composition law, the mesh, the pentagon value and all decompositions in exact arithmetic
over $\Q$ and $\Q(\sqrt6)$ (about $6$\,min on four processes).
\end{proof}

\subsection{The four bases under depolarisation}\label{sec:T95}

\begin{proposition}\label{prop:T95}
Let $\eta\le1$ and let each basis $B_i$ ($i=0,\dots,3$) be measured with depolarised effects
$(1-\eta)\Pi_x+\eta I/3$, $x\in B_i$. The four noisy bases are jointly measurable if and only if
$\eta\ge(15-6\sqrt2)/17\approx0.3832$. The same threshold holds already for $B_1,B_2,B_3$.
\end{proposition}
Both sides are certificates in $\Q(\sqrt2)$: an explicit joint POVM with 12 rank-one elements, and a dual witness
(with $Y_{B_0}=I$ and parameters $\alpha=6-6\sqrt2$, $\beta=4$) whose 81 positivity conditions are explicit sums of
squares; for $\eta$ above the threshold one mixes with a trivial POVM. In Lean $\sqrt2$ is a real parameter $s$ with
$s\cdot s=2$ (\leanid{YuOhIncompat.jointlyMeasurable_iff}, \leanid{YuOhIncompat.jointlyMeasurable_three_iff}). The
method is the standard SDP formulation of incompatibility robustness under white noise \cite{HKR2015,DFK2019,Uola2015};
the exact value appears to be new, but it is a small result.

\subsection{The orthogonal pairs: standard versus KS-consistent joint measurability}\label{sec:pairs}

Each of the twelve pairs $c=\{f,b\}$ (face, body) is measured by the four-outcome POVM $E^\eta_c$ of
\eqref{eq:ctxeff}, i.e.\ $\{I-\Pi_f-\Pi_b,\Pi_f,\Pi_b,0\}$ mixed with $\eta I/4$. Let $t_3$ and $t_{12}$ be the
standard joint-measurability thresholds of the three pairs through the body ray $(1,1,1)$ and of all twelve pairs.

\begin{proposition}\label{prop:triple}
Let $\eta\le1$.
(a) The twelve noisy pairs are KS-consistently jointly measurable iff $\eta\ge1/2$; the same threshold $1/2$ holds for
the three pairs through $(1,1,1)$.
(b) The three pairs through $(1,1,1)$ are (standardly) jointly measurable iff $\eta\ge 2\sqrt3/9\approx0.3849$;
thus $t_3=2\sqrt3/9$.
\end{proposition}
Part~(a): an explicit 20-element joint POVM at $\eta=1/2$ and a dual witness written as a sum of squares, checked with
integer matrices (\leanid{YuOhJointMeas.rayConsistentJM_iff}, \leanid{YuOhJointMeas.isLeast_rayConsistentJM},
\leanid{YuOhJointMeas.isLeast_rayConsistentJM_triple}). Part~(b): 64 sum-of-squares certificates and an explicit joint
POVM over $\Z[\sqrt3]$ (\leanid{YuOhPairsStdJM.isLeast_stdJM_triple}).
An explanation (not used in the proofs): twirling with respect to $\Pi_b$ reduces the three pairs through $b$ to a
qubit trine in the plane $b^\perp$ with a ``flag'' (loss) outcome of weight $\eta/2\cdot I$. A shared flag
(KS-consistent) leaves exactly the trine, whose joint-measurability visibility is $2/3$
(sufficiency \cite{LSW2011}; necessity \cite{KunjwalGhosh2014}, see the erratum \cite{LSW2017Erratum}; cf.\
\cite{Busch1986}), which
gives $1/2$; independent flags (standard) give $2\sqrt3/9$. In this sense the value $1/2$ is known in substance; the
value $2\sqrt3/9$ does not follow from the trine alone.

\begin{proposition}\label{prop:T102}
$43/100\le t_{12}\le 11/25$. In particular $t_3=2\sqrt3/9<t_{12}<1/2$: on $[11/25,1/2)$ the twelve pairs are jointly
measurable but not KS-consistently jointly measurable, and the twelve pairs are strictly more incompatible than the
three pairs through one body ray.
\end{proposition}
The lower bound is a \emph{clustered} rational dual witness: the twelve pairs are split into two groups of six, and
positivity is verified by $2\times4096$ integer $LDL^{\mathsf T}$ tests instead of $4^{12}$; the upper bound is an
explicit joint POVM with 1427 elements at $\eta=11/25$, together with monotonicity in $\eta$
(\leanid{YuOhPairsStrict.stdJM_pairs_bounds_strict}, \leanid{YuOhPairsStrict.forty_three_div_hundred_le_of_stdJM},
\leanid{YuOhPairsStrict.stdJM_eleven_div_twentyfive}, \leanid{YuOhPairsStrict.stdJM_mono}). Already four pairs are
incompatible for $\eta<2/5$ (\leanid{YuOhPairsStrict.two_fifths_le_of_stdJM_four}).

\begin{remark}[numerical]\label{rem:t12}
Symmetrised primal and dual SDPs give $t_{12}\approx0.4382197556$ (ten digits, bracket of width $1.1\cdot10^{-10}$).
This value is floating-point certified only: the lower bracket was checked with double-precision eigenvalues, not
with interval arithmetic. No integer relation of degree $\le6$ and small height was found for it. Numerically, six
pairs give $\approx0.43613$; two pairs sharing a body ray give $(1+\sqrt2-\sqrt3)/2$ and two pairs sharing a face ray
$(20-6\sqrt2)/41$ (numerical identification, not proved).
\end{remark}

The phenomenon that standard joint measurability is strictly weaker than joint measurability with consistent
assignments on shared elements is standard \cite{Guhne2023}; Propositions~\ref{prop:triple} and~\ref{prop:T102}
quantify it for the Yu--Oh pairs.

\subsection{The thirteen dichotomies}\label{sec:T100}

\begin{proposition}[certified bounds]\label{prop:T100}
Let $\etaP$ be the joint-measurability threshold of the thirteen noisy dichotomies $P^\eta_x$. Then
\[
  0.4040236078<\eta_0:=\frac{327805432187}{811352172937}\le\etaP\le0.404023609 .
\]
\end{proposition}
The dual side enumerates the $2^{13}$ assignments recursively with a positivity test, under \lean{decide +kernel};
the primal side is an explicit joint POVM with 84 rank-one elements with integer directions
(\leanid{YuOhDichotomyJM.dichotomyJM_threshold}, \leanid{YuOhDichotomyJM.etaLo_le_of_dichotomyJM},
\leanid{YuOhDichotomyJM.dichotomyJM_of_etaHi_le}). Outside Lean, an exact certificate (a rational dual witness that is
positive definite on all $2^{13}$ subsets of rays, and a rational joint POVM with exact marginals; script
\texttt{yuoh\_jm/yuoh.A.jm.eta\_exact.py}) gives a rational bracket of width $6.0\cdot10^{-121}$, inside the Lean bracket,
so $\etaP=0.40402360851554930498\ldots$; numerically, PSLQ on $700$ digits finds no integer polynomial of degree
at most $14$ with coefficients up to $10^{40}$ vanishing at $\etaP$, and LLL on a $1000$-digit solution of the KKT system
none of degree at most $80$ (a heuristic, not a theorem).

\subsection{The window: noncontextual but incompatible}\label{sec:window}

Let $\etac=\inf\{\eta:\ \{E^\eta_c\}_{c}\ \text{is jointly measurable}\}$ be the standard joint-measurability
threshold of the sixteen noisy contexts. The set of such $\eta$ is an interval $[\etac,1]$
(\leanid{YuOhWindow.ContextsStdJM.mono}). Let $\eta^{A,\mathrm{KS}}_{JM}$ be the corresponding KS-consistent threshold.

\begin{proposition}\label{prop:T105}
Let $\eta\le1$. If the sixteen noisy contexts of model~A are jointly measurable at noise level $\eta$, then
$\eta\ge48263384/95999981>0.50274$; they are jointly measurable for $50567/100000\le\eta\le1$. Thus
\[
  0.50274<\frac{48263384}{95999981}\le\etac\le\frac{50567}{100000}=0.50567 .
\]
\end{proposition}
The lower bound is a \emph{clustered} rational dual witness, as for Proposition~\ref{prop:T102}: the contexts are split
into four overlapping clusters of five contexts (the four bases together with one pair, and three clusters consisting
of a basis $B_i$, $i\ge1$, and the four pairs on its rays), and positivity is verified by 22528 integer tests of $3\times3$ matrices
under \lean{decide +kernel} (\leanid{YuOhContextsJM.etaLower_le_of_contextsStdJM},
\leanid{YuOhContextsJM.not_contextsStdJM_of_lt_etaLower}). The upper bound is an explicit rational joint POVM with
8946 elements at $\eta=50567/100000$, together with monotonicity; its marginals are checked by the kernel on packed
natural-number sums (\leanid{YuOhContextsJM.contextsStdJM_etaHi}, \leanid{YuOhContextsJM.contextsStdJM_of_etaHi_le},
\leanid{YuOhContextsJM.contextsStdJM_bracket}). A smaller clustered witness (16384 tests) gives the simpler bound
$\etac\ge\eta_w:=1003234/1999997>0.5016$, in particular incompatibility at $\eta=1/2$
(\leanid{YuOhWindowWide.etaWide_le_of_contextsStdJM}, \leanid{YuOhWindowWide.not_contextsStdJM_of_lt_etaWide},
\leanid{YuOhWindowWide.not_contextsStdJM_half}). Reading off the dichotomies (Lemma~\ref{lem:marg}) only gives
$\etac\ge\etaP\approx0.40402$; the correlations inside a context make the contexts strictly more incompatible than
their marginals. In the terminology of \cite{DFK2019}, mixing with the trivial measurement with uniform outcome
distribution (the noise of model~A) defines the incompatibility random robustness, while the noise of
Proposition~\ref{prop:T95} is depolarising noise; thus $1-\etac$ is the critical visibility of the sixteen contexts for
random noise.

\begin{remark}[a sharper bracket outside Lean]\label{rem:etac}
Exact rational certificates outside Lean give
\[
  0.5056602933<\frac{404528234694712}{799999999999967}\le\etac\le\frac{4745805664383298307}{9385353775060625000}<0.5056608178,
\]
a bracket of width $5.2\cdot10^{-7}$ inside that of Proposition~\ref{prop:T105}. The five outcomes of a basis with
vanishing ideal effect all have the effect $(\eta/8)I$ and can be merged, which leaves $4^{16}$ outcome tuples. The
lower side is a rational dual witness $\{W_c(s)\}$; that $\sum_cW_c(o_c)\succ0$ for all tuples $o$ is proved by a cover
of $\R P^2$ by $399$ dyadic boxes: on each box the outcomes of a context that are dominated there are discarded (an
exact bound on a quadratic form), and each of the $1.25\cdot10^5$ remaining tuples is tested exactly by leading
minors. The upper side is an explicit joint POVM with $6483$ rational positive semidefinite elements whose $64$
marginals are exact. The script \texttt{yuoh\_stdjm/yuoh.A.stdjm.eta\_exact.py} checks both sides (about $10$\,s).
Numerically (column generation with $B_3$ symmetrisation) $\etac\approx0.5056603234$, so the Lean upper bound of
Proposition~\ref{prop:T105} is within $10^{-5}$ of $\etac$. The interval $0.5056536\le\etac\le0.5056596$ given here in
version~1 (floating point, not certified) was inaccurate: it excludes $\etac$.
\end{remark}

\begin{proposition}[KS-consistent joint measurability]\label{prop:etaA}
Let $\eta\le1$. If the sixteen noisy contexts of model~A are KS-consistently jointly measurable at noise level $\eta$,
then $\eta\ge403418988/736752875>0.54756$; they are KS-consistently jointly measurable for $10953/20000\le\eta\le1$.
Thus
\[
  0.54756<\frac{403418988}{736752875}\le\eta^{A,\mathrm{KS}}_{JM}\le\frac{10953}{20000}=0.54765 .
\]
A KS-consistent joint POVM of the contexts at $\eta$ yields a KS-noncontextual model of $e_\eta(\rho)$ for every state
$\rho$, and KS-consistent joint measurability implies standard joint measurability. At $\eta=50567/100000$ the sixteen
noisy contexts are jointly measurable but not KS-consistently jointly measurable; hence
$\etac\le0.50567<0.54756<\eta^{A,\mathrm{KS}}_{JM}$.
\end{proposition}
The lower bound is an integer dual witness verified on all 8192 global assignments; the upper bound is an explicit
$B_3$-symmetric rational POVM on the $2^{13}$ assignments, stored as 552 orbit representatives and expanded and checked
element by element by the kernel (the group tables are not assumed correct)
(\leanid{YuOhContextsKS.contextsKSJM_bracket}, \leanid{YuOhContextsKS.etaKS_le_of_contextsKSJM},
\leanid{YuOhContextsKS.contextsKSJM_etaKSHi}, \leanid{YuOhContextsKS.ContextsKSJM.contextsStdJM},
\leanid{YuOhContextsKS.one_mem_stateNCWeights_of_contextsKSJM};
\leanid{YuOhContextsSeparation.contextsStdJM_and_not_contextsKSJM},
\leanid{YuOhContextsSeparation.contextsKSJM_strictly_stronger}). That a joint POVM on global assignments gives a
noncontextual model for every state is the standard argument (the hidden variable is the outcome of the joint
measurement; it is one direction of the generalised Fine theorem of \cite{LSW2011}), and that standard joint
measurability is weaker than joint measurability given the choice of context joints is known in general
\cite{LSW2011,Kunjwal2014,Guhne2023}; qualitatively, the separation is the gap between pairwise and ``given-choice''
joint measurability discussed there. What is new here is the pair of brackets and the machine-checked strict
separation, quantified for a state-independent KS set. Outside Lean the bracket can be narrowed: solving the primal SDP
after removing the linearly dependent marginal constraints (rank 42 of 80) and rounding the dual and the primal
solutions to rational certificates (positivity on all 8192 assignments and exactness of all 80 marginals checked in
exact rational arithmetic, Python) gives $0.5475645499\le\eta^{A,\mathrm{KS}}_{JM}\le0.5475645545$; we found no closed
form for this value.

\begin{corollary}\label{cor:window}
If $3\sqrt{33}-17\le\eta<48263384/95999981$ (in particular for $\eta=1/4$ and $\eta=1/2$), then every state
$\rho\in M_3(\C)$ is KS-noncontextual under model~A, while the sixteen noisy context measurements are not jointly
measurable. Moreover $\etaP\le\etac<\eta^{A,\mathrm{KS}}_{JM}$.
\end{corollary}
\begin{proof}
Noncontextuality is Theorem~\ref{thm:T98}, incompatibility is Proposition~\ref{prop:T105}. For the last statement: if
the contexts had a joint POVM, then by Lemma~\ref{lem:marg} reading, for each ray, its bit in one context containing it
would give a joint POVM for the dichotomies $P^\eta_x$ with the same $\eta$; the strict inequality is
Proposition~\ref{prop:etaA}.
\end{proof}
Lean: \leanid{YuOhContextsJM.yuOh_window_lower}; the earlier windows $[3\sqrt{33}-17,\eta_w)$ and
$[3\sqrt{33}-17,\eta_0)$, the latter obtained from the dichotomies alone, are \leanid{YuOhWindowWide.yuOh_window_wide}
and \leanid{YuOhWindow.yuOh_window}, with \leanid{YuOhWindow.dichotomyJM_of_contextsStdJM} and
\leanid{YuOhWindow.yuOh_window_quarter}. The window $[0.23369,\,0.50274]$ is machine-checked at both ends, its ends
differ by a factor of more than two, and its upper end is within $3\cdot10^{-3}$ of $\etac$
(Proposition~\ref{prop:T105}). The gap itself is known qualitatively (see the introduction for the relation to
\cite{LSW2011,Kunjwal2014,XuCabello2019,Selby2023,TavakoliUola2020}), and Corollary~\ref{cor:window} is a quantitative,
machine-checked instance of it for a state-independent contextuality set. It is the KS analogue of the fact that
incompatibility does not imply Bell nonlocality \cite{QBHB2016,BeneVertesi2018}.

\subsection{A hierarchy of thresholds}\label{sec:hier}

Collecting the results for model~A,
\[
  \tfrac{8}{83}<3\sqrt{33}-17<\etaP<t_{12}<\tfrac12<\etac<\eta^{A,\mathrm{KS}}_{JM},
\]
with the approximate values $0.0964$, $0.23369$, $0.40402$, $0.43822$, $0.5$, $0.50566$, $[0.54756,0.54765]$. The thresholds
are, in order: noncontextuality of the maximally mixed state, of all states, joint measurability of the thirteen
dichotomies, of the twelve pairs, KS-consistent joint measurability of the pairs, standard and KS-consistent joint
measurability of the sixteen contexts. Status: every inequality of the chain is proved in Lean, via
$\etaP\le0.404023609<43/100\le t_{12}\le11/25<1/2<0.50274<\etac\le0.50567<0.54756<\eta^{A,\mathrm{KS}}_{JM}$
(Propositions~\ref{prop:T100}, \ref{prop:T102}, \ref{prop:T105} and~\ref{prop:etaA}); the approximate value
$0.43822$ is numerical (Remark~\ref{rem:t12}), and $0.50566$ is the rounding of the exact bracket of width
$5.2\cdot10^{-7}$ outside Lean (Remark~\ref{rem:etac}).
KS-consistent joint measurability of the contexts is the same as a noncontextual model of $e_\eta(\rho)$ that is affine in
$\rho$, so the gap between $3\sqrt{33}-17$ and $\eta^{A,\mathrm{KS}}_{JM}$ is the price of requiring a single
state-independent noncontextual model instead of one for each state.

\paragraph{The Mermin--Peres square, Mermin's star and CEG-18.} The strict separation of the two notions of joint measurability is not special
to the Yu--Oh set. Consider the six noisy contexts of the Mermin--Peres square \cite{Peres1990,Mermin1990} under model~A and the analogues of
Definition~\ref{def:jm} on $\C^4$ (one value per observable, $2^9$ global assignments). An explicit rational joint POVM
with 975 elements shows that the contexts are jointly measurable at $\eta=29/50$, whereas a KS-consistent joint POVM
exists if and only if
\[
  \eta\ge\eta^{\mathrm{KS}}_{JM}(\mathrm{MP})=\frac{63+\sqrt{17}}{114}\approx0.58879917\qquad(\eta\le1),
\]
the larger root of $171\eta^2-189\eta+52$ (Lean, Table~\ref{tab:claims}). Hence standard joint measurability of the contexts is
strictly weaker than KS-consistent joint measurability. The value was found by solving exactly the SDP symmetrised under
conjugation by the two-qubit Pauli group (32 classes of global assignments instead of $2^9$) with a symmetric dual ansatz;
$\sqrt{17}$ enters through the discriminant of the eigenvalues of the dual matrices. Both bounds are checked in Lean over
$\Q(\sqrt{17})$: the lower one by a dual witness with $512$ exact $LDL^{\mathsf T}$ certificates over $\Z[\sqrt{17}]$, the
upper one by an explicit KS-consistent joint POVM of rank-one elements $W_g=\kappa_g u_gu_g^{\mathsf T}$ with entries in
$\Q(\sqrt{17})$, whose $48$ marginals are verified exactly; mixing with $I/512$ gives all larger $\eta\le1$. (Earlier
rational certificates gave the bracket $[2355044/3999953,\,59/100]$.) The standard joint-measurability threshold of
the square is
\[
  \eta_c(\mathrm{MP})=\frac{34+12\sqrt2}{93}\approx0.54807057<\eta^{\mathrm{KS}}_{JM}(\mathrm{MP})=\frac{63+\sqrt{17}}{114},
\]
the root of $279\eta^2-204\eta+28$ in $(1/2,1)$, by exact certificates over $\Q(\sqrt2)$ outside Lean: a dual witness
with three parameters whose positivity is checked on all $8^6$ outcome tuples, and an explicit joint POVM of $1440$
rank-one elements whose $48$ marginals are exact (script \texttt{mp\_std\_jm\_exact.py}; we make no claim that the
optimal POVM is unique). For the five noisy contexts of Mermin's star \cite{Mermin1990} (three qubits, $16$ outcomes each) the
standard joint-measurability threshold is exactly
\[
  \eta_c(\text{star})=\frac{16}{25}<\eta^{\mathrm{KS}}_{JM}(\text{star})=0.6500350264\ldots,
\]
with both bounds on $\eta_c(\text{star})$ checked in Lean. The lower bound follows by weak duality from the integer witness
$Y_{c,s}=6I-10(\Pi_{c,s}+\Pi_{c,s\oplus1111})$ on the outcomes $s$ allowed by the product rule and $Y_{c,s}=I$ on the
others ($\Pi_{c,s}$ the projector of outcome $s$ of context $c$, $E^\eta_{c,s}=(1-\eta)\Pi_{c,s}+\eta I/16$):
$\sum_{c,s}\operatorname{tr}(Y_{c,s}E^\eta_{c,s})=250\eta-160$, and $\sum_cY_{c,o_c}\succeq0$ is checked by the
kernel on all $16^5$ outcome tuples (they reduce to $5^5$ classes and $108$ Pauli orbits, each with an exact
decomposition $mZ=\sum_kd_ku_ku_k^\dagger$, $d_k\ge0$, over $\Z[i]$). The upper bound is an explicit joint POVM at $\eta=16/25$ given by
$105$ Pauli-orbit representatives $G=BHB^\dagger$, $B$ over $\Z[i]$ and $H\succeq0$ rational $2\times2$, whose $45$
coarse-grained marginals are verified exactly; mixing with $I/16^5$ gives all larger $\eta\le1$
(\leanid{StarStdJMExact.starContextsStdJM_isLeast}, \leanid{StarStdJMExact.starContextsStdJM_iff}; both certificates
are also checked independently of Lean by \texttt{star\_std\_jm\_exact.py}). Since
$16/25<663633/1020920\le\eta^{\mathrm{KS}}_{JM}(\text{star})$, the separation of the two notions is strict and
machine-checked (\leanid{StarStdJMExact.starContextsStdJM_and_not_contextsKSJM}); the upper value $0.6500350264\ldots$
is a rigorous bracket outside Lean (Section~\ref{sec:atlas}). This is a second quantitative instance of the
gap discussed in \cite{LSW2011,Kunjwal2014}, and for the star both of its ends are now rigorous.
A third instance, outside Lean, is CEG-18 \cite{CEG1996}, with its nine noisy bases $E^\eta_c(s)=(1-\eta)P_c(s)+\eta I/16$ in
$\R^4$ (Section~\ref{sec:atlas}): exact rational certificates give its standard joint-measurability threshold
$\eta_c(\text{CEG-18})=0.6225937785445763\ldots$, within the rational bracket
$[0.622593778544576374,\,0.622593778544576382]$ of width $7.8\cdot10^{-18}$ (all digits shown are certified), so
\[
  \eta_c(\text{CEG-18})<0.6225937785445764<0.6594885973<\eta^{\mathrm{KS}}_{JM}(\text{CEG-18}).
\]
The twelve outcomes of a basis with vanishing ideal effect are merged, which leaves $5^9$ outcome tuples; the lower
side is a rational dual witness whose sums are checked positive definite on all $5^9$ tuples by exact minors, and the
upper side is an explicit joint POVM of $288$ rational rank-one elements with an exact correction of the marginals
(script \texttt{ceg18\_stdjm/ceg18.A.stdjm.eta\_exact.py}, about $15$\,s; the KS-consistent lower bound is that of
\texttt{ceg18\_ks\_bracket.py}). Unlike the square and the star, this threshold appears to have no simple closed
form: lattice reduction on a $1150$-digit value obtained from the KKT system finds no integer polynomial of degree
at most $24$ and height below $10^{40}$ vanishing there (a heuristic, as the digits are not certified).
One level lower, the eighteen noisy dichotomies $E^\eta_v=(1-\eta)\Pi_v+\eta I/2$ of CEG-18 are jointly measurable if
and only if $\eta\ge\etaP(\text{CEG-18})$, where
\[
  0.418342632665675761722169430\le\etaP(\text{CEG-18})\le0.418342632665675761727986045
\]
(width $5.8\cdot10^{-21}$; exact certificates outside Lean: a rational dual witness whose sums are positive definite
for all $2^{18}$ outcome vectors, and an explicit rational parent POVM on $218$ outcomes whose $18$ marginals are exact;
script \texttt{ceg18\_jm/ceg18.A.jm.eta\_exact.py}, a few seconds). The analogue of the chain for the Yu--Oh set is
\[
  \tfrac29<\tfrac27<\etaP(\text{CEG-18})<\eta_c(\text{CEG-18})<\eta^{\mathrm{KS}}_{JM}(\text{CEG-18}),
\]
with the approximate values $0.2222$, $0.2857$, $0.41834$, $0.62259$, $0.65949$: noncontextuality of $I/4$ and of all
states (Table~\ref{tab:atlas}), joint measurability of the dichotomies, and standard and KS-consistent joint
measurability of the bases. Here $\etaP\le\etac$ holds in general, since a joint POVM of the contexts yields one of
their marginals, whereas $2/7<\etaP$ is only a comparison of two certified numbers, not a general implication
(joint measurability of the dichotomies does not reproduce the correlations within a basis).
The lower end of the chain is exact for the square as well: its all-state
threshold is $2/5$ (Proposition~\ref{prop:mpall}, exact certificate outside Lean; Lean gives $[2/5,(63+\sqrt{17})/114]$,
Table~\ref{tab:atlas}), strictly below $\eta_c(\mathrm{MP})$.

\section{Beyond Yu--Oh: model-A thresholds of other scenarios}\label{sec:atlas}

To put the numbers of Section~\ref{sec:case} in context we computed the thresholds of model~A for six other standard
contextuality scenarios (Table~\ref{tab:atlas}): KCBS \cite{KCBS08}, the Mermin--Peres square
\cite{Peres1990,Mermin1990}, CEG-18 \cite{CEG1996}, Mermin's star \cite{Mermin1990}, Kernaghan's 20 rays
\cite{Kernaghan1994} and the two-qubit doily. The status column distinguishes three levels: \textbf{L} --- proved in
Lean for all states; \textbf{S} --- proved in Lean exactly for the state named (hence a Lean lower bound on the all-state
threshold, marked \textbf{L} in the last column); \textbf{num} --- numerical only. The superscript $^{c}$ marks
statements proved by exact certificates outside Lean
(an entry with $^{c}$ and no letter is rigorous, but outside Lean only), and ``---'' a value that was not computed.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{0.13\textwidth}>{\centering}p{0.06\textwidth}>{\raggedright}p{0.21\textwidth}>{\raggedright}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.255\textwidth}@{}}
\toprule
scenario & $N$ & state-independent threshold (min over states) & worst state found; its threshold & all-state
threshold (max over states) \\
\midrule
KCBS & 4 & $0$ \textbf{L} ($I/3$ is noncontextual for all $\eta$) & KCBS-optimal state; $(40-12\sqrt5)/55$ \textbf{L} &
$(40-12\sqrt5)/55\approx0.2394$ \textbf{L} \\
Yu--Oh & 4, 8 & $8/83\approx0.0964$ at $I/3$ \textbf{S}$^{a}$ & $\psi$ (Cor.~\ref{cor:VSD}); $3\sqrt{33}-17$ \textbf{L} &
$3\sqrt{33}-17\approx0.2337$ \textbf{L} \\
Mermin--Peres square & 8 & $1/3$ \textbf{L}$^{b}$ & $|00\rangle$; $2/5$ \textbf{S} & $\ge2/5$ \textbf{L},
$\le(63+\sqrt{17})/114$ \textbf{L}; $=2/5$$^{c}$ (Prop.~\ref{prop:mpall}) \\
CEG-18 & 16 & $2/9$ \textbf{L}$^{b}$ & a ray of the set; $2/7$ \textbf{S} & $\ge2/7$ \textbf{L};
$=2/7$$^{c}$ (Prop.~\ref{prop:cegall}) \\
Mermin's star & 16 & $2/5$ \textbf{L}$^{b}$ & GHZ state; $16/31\approx0.516$ \textbf{S} & $\ge16/31$ \textbf{L},
$\le13/25$$^{c}$; $=16/31$ \textbf{num} \\
Kernaghan-20 & 16 & $1/5$$^{c}$ & six critical states (two orbits, none a ray), e.g.\ $\psi_\star\propto(0,\phi,0,1)$;
$(108-44\sqrt5)/31$$^{c}$ & $=(108-44\sqrt5)/31\approx0.31010$$^{c}$ (Prop.~\ref{prop:kern20}) \\
doily (two qubits) & 8 & $2/5$ \textbf{L}$^{b}$ & $|00\rangle$$^{d}$; $4/9$ \textbf{S} & $\ge4/9$ \textbf{L}; --- \\
\bottomrule
\end{tabular}
\caption{Thresholds of model~A and their status. The state-independent threshold is the largest $\eta$ below which
every state is contextual; the all-state threshold is the smallest $\eta$ from which every state is noncontextual. In
all rows the state-independent threshold is attained at the maximally mixed state. $N$ is the number of local outcomes
of a context (for Yu--Oh, contexts of two different sizes occur). $^{a}$Exact for $I/3$ in Lean; that no state is less
robust follows from the optimal state-independent inequality of \cite{Kleinmann2012} (outside Lean).
$^{b}$For the square and the star the Lean lower bound holds for every empirical model satisfying the product rule of
the contexts; the product rule
for Born models is an operator identity checked in Lean, while the passage from $\rho$ to the table of probabilities is
immediate but not formalised. For CEG-18 the lower bound holds for every assignment of ray probabilities summing to one
on each basis. For the doily the lower bound is proved in Lean both for every model satisfying the product rule and
for every $\rho$, with the Born tables computed from the Pauli matrices over $\Z[i]$. $^{c}$Rigorous, outside Lean: exact certificates checked in Python (Propositions~\ref{prop:mpall}, \ref{prop:cegall} and~\ref{prop:kern20} and, for the star, the
paragraph after Proposition~\ref{prop:cegall}; the earlier bounds are in item~(3)).
In the Kernaghan-20 row $\phi=(1+\sqrt5)/2$; the all-state threshold is attained exactly on six pure states, two
orbits of the symmetries of the set, and none of them is a ray of the set. $^{d}$For the doily no search for
the worst state was made; the entry is the threshold of $|00\rangle$ only.}
\label{tab:atlas}
\end{table}

\paragraph{Observations.} (1)~For KCBS and Yu--Oh the thresholds are irrational and are attained on states that are
not eigenstates of a context; for the square, CEG-18 and the star the candidates for the worst case are common
eigenstates of a context and the thresholds are rational. This is not a rule for larger sets: for Kernaghan-20 the
all-state threshold $(108-44\sqrt5)/31$ is a quadratic irrationality, and it is attained exactly on six pure states
(Proposition~\ref{prop:kern20}), none of which is a common eigenstate of a context or a ray of the set; every other state, mixed or pure, has a
strictly smaller threshold (the rays of the set reach only $4/13\approx0.3077$, numerically). The rational per-state values are explained by a general lemma: if a
witness $y\ge0$ vanishes on the support of $e(\rho)$ and $\sum_c y(c,g|_c)\ge1$ for every assignment $g$, then
$e_\eta(\rho)$ is contextual for $\eta<N/\sum_{c,s}y(c,s)$ (\leanid{NoiseAtlasExtra.contextual_of_zero_cover}); e.g.\
$8/20$ for the Mermin--Peres square and $16/56$ for CEG-18. For the square and CEG-18 this per-state value is the all-state
threshold (Propositions~\ref{prop:mpall} and~\ref{prop:cegall}); for the star this is only supported numerically (item~(3)). (2)~The state-independent inequalities (Cabello's inequality for the square \cite{Cabello2008}, the parity
inequality for CEG-18 \cite{CEG1996}, Mermin's inequality for the star \cite{Mermin1990}) are optimal at the maximally mixed state but not at the worst
state. (3)~The worst-case values of the rows for the square, CEG-18 and the star were found numerically (see-saw optimisation from all common
eigenstates of contexts and thousands of random starts); for the square the value is proved
(Proposition~\ref{prop:mpall}), and so is the value for CEG-18 (Proposition~\ref{prop:cegall}); for the star it is not. For the Mermin--Peres square there are two
upper bounds. In Lean, a KS-consistent joint POVM of the noisy contexts yields, for every two-qubit state $\rho$, a
noncontextual model of $e_\eta(\rho)$ (\leanid{NoiseAtlasAllExact.allStatesNC_of_mpContextsKSJM}); with the exact
threshold of Section~\ref{sec:hier} the all-state threshold lies in $[2/5,(63+\sqrt{17})/114]$
(\leanid{NoiseAtlasAllExact.mp_allStates_threshold_bounds_sqrt17}; an earlier rational POVM gave the bound $59/100$,
\leanid{NoiseAtlasAll.mp_allStates_threshold_bounds}). Outside Lean, a $\rho$-dependent certificate lowers this to
$1/2$: for each of the $2^9$ global assignments $g$ a quartic $q_g(\psi)$ in $\psi\in\R^4$, a sum of squares with an
exact rational positive definite Gram matrix, such that
$\sum_{g|_c=s}q_g(\psi)=(\psi^{\mathsf T}E_{c,s}\psi)(\psi^{\mathsf T}\psi)$ identically for all $48$ pairs $(c,s)$,
$E_{c,s}$ the noisy effects at $\eta=1/2$. The effects are real, so $b_g=\sum_i\lambda_iq_g(\psi_i)$ with
$\mathrm{Re}\,\rho=\sum_i\lambda_i\psi_i\psi_i^{\mathsf T}$ is a noncontextual model of $e_{1/2}(\rho)$, and mixing with
the uniform model covers all $\eta\ge1/2$ (script \texttt{mp\_allstates\_half.py}). Hence the all-state threshold of the
square lies in $[2/5,1/2]$; Proposition~\ref{prop:mpall} below closes this gap. State-independent models cannot close the gaps:
the least noise admitting a KS-consistent joint POVM of the contexts is exactly $(63+\sqrt{17})/114\approx0.58879917$ for
the square (Lean, Section~\ref{sec:hier}); for Mermin's star it is $0.6500350264\ldots$, an algebraic number of
degree~$16$ enclosed in a rational bracket of width $3.5\cdot10^{-34}$ (outside Lean, \texttt{star\_ks\_bracket.py}),
and at least $663633/1020920\approx0.6500343$ in Lean (\leanid{KSJointStar.starKS_lower_of_contextsKSJM}); the upper end of this bracket is an explicit
KS-consistent joint POVM $\{W_g\}$, so, exactly as for the square, $b_g=\operatorname{tr}(\rho W_g)$ is a noncontextual model
of $e_\eta(\rho)$ for every three-qubit state $\rho$ and the all-state threshold of the star is at most $0.65003503$
(outside Lean; a $\rho$-dependent model lowers this to $13/25$, see below; the smaller standard threshold $\eta_c(\text{star})=16/25$ of Section~\ref{sec:hier}, proved in Lean,
gives no such bound, because its joint POVM is not KS-consistent); for CEG-18,
$0.6594885973<\eta^{\mathrm{KS}}_{JM}(\text{CEG-18})<0.6594885977$ (exact rational certificates, all $2^{18}$ global
assignments, outside Lean, \texttt{ceg18\_ks\_bracket.py}), strictly above its standard threshold
$\approx0.62259$ (Section~\ref{sec:hier}). All three values are strictly above the all-state thresholds (for the star
by the bound $13/25$ below). The CEG-18 lower bound is an integer-scaled rational dual witness, checked in Python; the
weak-duality step it relies on is the general Lean lemma \leanid{KSJointBound.sum_trace_nonneg_of_ksjm}. The upper bound
is an explicit KS-consistent joint
POVM whose $144$ marginals are checked exactly. (4)~The KCBS row is the pentagram analogue of
Section~\ref{sec:case}: there the threshold is attained on the KCBS-optimal state and equals $V/(1+V)$ with
$V=(4\sqrt5-8)/3$ the relative violation of the five-cycle inequality \cite{KCBS08,AQBCC13}, whereas for the Yu--Oh set
the optimal state-dependent inequality has to be found (Corollary~\ref{cor:VSD}). (5)~For the doily the
state-independent lower bound $2/5$ is known: the inequality of \cite{Cabello2010} has noncontextual bound $9$ and
quantum value $15$ for every state, so it detects contextuality of every state for $\eta<(15-9)/15$; what we add is only its tightness, an explicit noncontextual model at $\eta=2/5$
(paragraph on Kernaghan-20 and the doily below), and a Lean proof of both sides.

\paragraph{All states: the square and CEG-18.} State-independent models cannot reach the all-state
thresholds (item~(3)), and the $\rho$-dependent sum-of-squares certificate above gives only $1/2$ for the square. A
piecewise model, defined on a fine cover of the real projective space, closes the gap for the square and for CEG-18. Let
$\Pi_c(s)$ be the projector of outcome $s\in\{0,1\}^3$ of context $c$ of the square and
$E^\eta_c(s)=(1-\eta)\Pi_c(s)+\eta I/8$, as in~\eqref{eq:ctxeff}.
\begin{proposition}\label{prop:mpall}
Under model~A, $e_\eta(\rho)$ is noncontextual for every two-qubit state $\rho$ and every $\eta\in[2/5,1]$, and
$e_\eta(|00\rangle\langle00|)$ is contextual for every $\eta<2/5$. Hence the all-state threshold of the Mermin--Peres
square is exactly $2/5$, and it is attained at $|00\rangle$.
\end{proposition}
\begin{proof}[Proof (exact certificate, outside Lean)]
The second statement is the zero-cover witness of observation~(1): $y$ is the indicator of $20$ pairs $(c,s)$ on
which $e(|00\rangle\langle00|)$ vanishes, $\sum_cy(c,g|_c)\ge1$ for all $2^9$ assignments $g$, and
$\langle y,e_\eta(|00\rangle\langle00|)\rangle=20\eta/8<1$ for $\eta<2/5$ (in Lean:
\leanid{NoiseAtlas.mp_state00_noncontextual_iff}). For the first statement it suffices, by
Theorem~\ref{thm:ratio}(a) with the noncontextual $u$, to take $\eta=2/5$. All $\Pi_c(s)$ are real symmetric
matrices, so $e_\eta(\rho)=e_\eta(\operatorname{Re}\rho)$, and $\operatorname{Re}\rho=\sum_i\lambda_iu_iu_i^{\mathsf T}$
with $\lambda_i\ge0$ and unit vectors $u_i\in\R^4$; since $\mathcal P$ is convex, it suffices to treat $\rho=uu^{\mathsf T}$,
$u\in\R^4$, $|u|=1$, and, replacing $u$ by $-u$, $u$ in one of the eight cones $\operatorname{cone}(e_1,\pm e_2,\pm e_3,\pm e_4)$.
Repeated bisection of an edge, $(v_j,v_k)\mapsto v_j+v_k$ (rescaled), subdivides them into $1664$ simplicial cones
$\operatorname{cone}(v_1,\dots,v_4)$ with rational $v_j$ and $v_j\cdot v_k>0$ for all $j,k$ in every leaf cone (the
initial cones have orthogonal generators). For $u=\sum_ja_jv_j$ with
$a_j\ge0$,
\[
  uu^{\mathsf T}=\sum_{j\le k}a_ja_kW_{jk},\qquad W_{jj}=v_jv_j^{\mathsf T},\quad W_{jk}=v_jv_k^{\mathsf T}+v_kv_j^{\mathsf T}\ (j<k),
\]
with $\tr W_{jk}>0$. For each of the $2745$ distinct generators $W=W_{jk}$ the certificate gives exact rational
weights $\lambda^W_g\ge0$, $\sum_g\lambda^W_g=1$, with
\[
  \sum_{g:\,g|_c=s}\lambda^W_g=\frac{\tr\bigl(WE^{2/5}_c(s)\bigr)}{\tr W}\qquad\text{for all $48$ pairs }(c,s).
\]
The right-hand side is linear in $W$ and $\sum_{j\le k}a_ja_k\tr W_{jk}=|u|^2=1$, so
$\sum_{j\le k}a_ja_k\tr(W_{jk})\,\lambda^{W_{jk}}$ is a convex decomposition of $e_{2/5}(uu^{\mathsf T})$ into the $q_g$;
the resulting model is piecewise quadratic in $u$. The generators $W_{jk}$ with $j<k$ are not positive
semidefinite, hence not states; this is harmless, because the certificate needs only that the normalised table
$\tr(WE^{2/5}_c(s))/\tr W$ lies in $\mathcal P$, a linear condition that does not involve positivity of $W$. The
script \texttt{mp\_allstates\_exact.py} checks the projectors, the $8$ bisection trees, the signs of all traces,
the $2745\times48$ marginal identities and the covering property of $y$ in exact rational arithmetic (about
15\,s). The weights were found by linear programming and made exact by rounding with an exact correction or by
solving on the support of a vertex solution.
\end{proof}
Numerically (linear programming), all $24$ common eigenstates of the contexts attain $2/5$. For CEG-18 the rays
are real as well, with $E^\eta_c(s)=(1-\eta)P_c(s)+\eta I/16$ and $2^{18}$ global assignments.
\begin{proposition}\label{prop:cegall}
Under model~A, $e_\eta(\rho)$ is noncontextual for every state $\rho$ on $\C^4$ and every $\eta\in[2/7,1]$, and
$e_\eta$ of the ray $(0,0,0,1)$ is contextual for every $\eta<2/7$. Hence the all-state threshold of CEG-18 is
exactly $2/7$.
\end{proposition}
\begin{proof}[Proof (exact certificate, outside Lean)]
The second statement is the zero-cover witness on $56$ pairs (observation~(1)). For the first we proceed as for
Proposition~\ref{prop:mpall}, with one change. All $18$ rays have threshold exactly $2/7$, and the generators
$\operatorname{sym}(u_0v^{\mathsf T})$ at a ray $u_0$ lie on a flat face of $\mathcal P$, so plain bisection does not
close at $\eta=2/7$ however fine the cover. We therefore use \emph{apex nodes}: in a cone with a vertex $p$ (a ray
of the set), $u=a_pv_p+y$ with $y$ in the opposite face, and
$uu^{\mathsf T}=a_p^2W_{pp}+2a_p\sum_{j\ne p}a_j\operatorname{sym}(v_pv_j^{\mathsf T})+yy^{\mathsf T}$, where $yy^{\mathsf T}$ is
covered recursively by a tree on the lower-dimensional face, on which the margins are positive. The cover has
$3938$ leaves and $2799$ apex nodes and uses exact weights for $3935$ generators; the script
\texttt{ceg18\_allstates\_exact.py} checks the trees, all $3935\times144$ marginal identities and the witness over all
$2^{18}$ assignments in exact rational arithmetic (about $30$\,s).
\end{proof}
\paragraph{All states: Mermin's star.} The reduction to real states does not apply to
Mermin's star in the standard basis (its observables involve $\sigma_y$), and we use a $\rho$-dependent model of
higher degree instead, a complex three-copy analogue of the certificate $1/2$ for the square in item~(3). Let
$m_3(\psi)=(\psi_i\psi_j\psi_k)_{i\le j\le k}\in\C^{120}$ for $\psi\in\C^8$, and let $E_{c,s}$ be the noisy effects of
the star at $\eta=13/25$. For each of the $2^{10}$ global assignments $g$ there is a Hermitian sum of squares
$q_g(\psi)=m_3(\psi)^\dagger G_g\,m_3(\psi)$, $G_g\succeq0$ over $\Q(i)$, with
\[
  \sum_{g:\,g|_c=s}q_g(\psi)=(\psi^\dagger E_{c,s}\psi)\,(\psi^\dagger\psi)^2\qquad\text{for all $80$ pairs $(c,s)$.}
\]
For $\rho=\sum_i\lambda_i\psi_i\psi_i^\dagger$ with $|\psi_i|=1$, $b_g=\sum_i\lambda_iq_g(\psi_i)$ is then a
noncontextual model of $e_{13/25}(\rho)$, and mixing with the uniform model covers all $\eta\ge13/25$. The $64$ real
Pauli operators $X^xZ^z$ act freely on the assignments, and the model is covariant, $q_{g\oplus\sigma(P)}(\psi)=q_g(P^{\mathsf T}\psi)$,
so $16$ Gram matrices of size $120\times120$ suffice. The script \texttt{star\_allstates/star.A.allstates.eta\_exact.py}
checks all $80$ identities for all $1024$ assignments and the positive definiteness of the $16$ Gram matrices in exact
arithmetic (about $30$\,s, together with two weaker certificates of degree two, $29/50$ and $113/200$). Hence the
all-state threshold of the star lies in $[16/31,13/25]$, strictly below its standard joint-measurability threshold
$16/25$. Numerically all $40$ common eigenstates of the contexts have threshold exactly $16/31$ and no state with a
larger threshold was found, so equality with $16/31$ is plausible, but it is not proved; the three-copy model itself
cannot reach it (its numerical optimum is $\approx0.51748$).

\paragraph{Kernaghan-20 and the doily.} Kernaghan's set consists of $20$ real rays in $\R^4$ and $11$ orthogonal bases
\cite{Kernaghan1994}; as for CEG-18, a context has $N=16$ outcomes (one bit per ray) and there are $2^{20}$ global
assignments. At $I/4$ the threshold is $1/5$: a zero-cover witness $y\ge0$ with $\langle y,u\rangle=5$ and an exact
noncontextual decomposition of $e_{1/5}(I/4)$ into $92$ assignments (outside Lean; script
\texttt{kern20\_si/ks4.A.graded.asi\_exact.py};
the method is that of \cite{Kleinmann2012}, and we claim no novelty for this value). Since $\langle y,e(I/4)\rangle=0$
and $e(I/4)$ charges every one-ray outcome, $y$ vanishes on all of them, so $\langle y,e(\rho)\rangle=0$ for every
state and $1/5$ is also the minimum over states. For all states the threshold is irrational, and the critical states
can be listed.
\begin{proposition}\label{prop:kern20}
Under model~A, $e_\eta(\rho)$ is noncontextual for every state $\rho$ on $\C^4$ and every $\eta\in[\eta_L,1]$, where
\[
  \eta_L:=\frac{108-44\sqrt5}{31}\approx0.3100970642
\]
is the root of $31\eta^2-216\eta+64$ in $[0,1]$; hence $\eta_b(\text{Kernaghan-20})=\eta_L$. Moreover, writing
$\eta^*(\rho)$ for the threshold of a single state $\rho$, $\eta^*(\rho)=\eta_L$ if and only if $\rho$ is one of the
six pure states
\begin{gather*}
  (0,\phi,0,1),\quad (0,0,\phi,1),\\
  (2-\sqrt5,2-\sqrt5,1,1),\quad (\sqrt5-2,2-\sqrt5,1,1),\quad (2-\sqrt5,1,2-\sqrt5,1),\quad (\sqrt5-2,1,2-\sqrt5,1)
\end{gather*}
(up to normalisation, $\phi=(1+\sqrt5)/2$), two orbits, of sizes $2$ and $4$, of the eight signed permutations that
preserve the set; none of them is a ray of the set, and every other state, pure or mixed, has $\eta^*(\rho)<\eta_L$.
\end{proposition}
\begin{proof}[Proof (exact certificates, outside Lean)]
\emph{Lower bound.} An integer witness $w$ with $30$ entries $\pm1$ satisfies $w\cdot q_g\ge0$ for all $2^{20}$
assignments; for real symmetric $W$, $w\cdot e_\eta(W)=(1-\eta)\tr(A_wW)+\eta\,\tfrac{11}{8}\tr W$, where $A_w=\sum_{c,s}w(c,s)B_c(s)$, the analogue of
$T_y$ in Corollary~\ref{cor:VSD}, has characteristic polynomial $(\lambda-1)^2(\lambda^2-\lambda-1)$. Its least eigenvalue $\lambda_-=(1-\sqrt5)/2$, with
eigenvector $\psi_\star\propto(0,\phi,0,1)$, gives contextuality of $\psi_\star$ for $\eta<\eta_L$. A second integer
witness with $68$ nonzero entries does the same for $(2-\sqrt5,2-\sqrt5,1,1)$, and the symmetries transport both to
all six states; so $\eta^*\ge\eta_L$ for each of them.

\emph{Upper bound.} We use a piecewise model as in Proposition~\ref{prop:cegall}, now at the irrational level
$\eta_L$. Near a critical state bisection does not close, but apex nodes at the critical state itself do: if
$A_w\psi=\lambda_-\psi$, then
\[
  w\cdot e_{\eta_L}\bigl(\operatorname{sym}(\psi v^{\mathsf T})\bigr)=(\psi\cdot v)\bigl((1-\eta_L)\lambda_-+\tfrac{11}{8}\eta_L\bigr)=0
  \qquad\text{for every }v\in\R^4,
\]
so all generators with a vertex at $\psi$ lie on the face of $\mathcal P$ cut out by $w$. We therefore add
\emph{star nodes}: a cell that contains a critical point $m\in\Q(\sqrt5)^4$ is split into the cones obtained by
replacing one vertex $v_j$ by $m$, for each $j$ in the support of the barycentric coordinates of $m$, and each of them
continues with an apex node at $m$. The cover has $3682$ leaves, $2332$ apex nodes and $38$ star nodes and uses $3757$
generators, each with an exact noncontextual table at its own level $\eta_g\le\eta_L$: rational, with rational
$\eta_g<\eta_L$, for the generators with rational vertices, and over $\Q(\sqrt5)$, exactly at $\eta_L$, for the $66$
generators with a vertex at a critical point; since the uniform table $u$ is noncontextual, $e_{\eta_L}$ of every
generator is noncontextual as well. With the lower bound, $\eta^*=\eta_L$ for the six states. (The cover was found by
adaptive bisection with star nodes and linear programming with column generation, made exact by re-solving on the
support.)

\emph{No other critical states.} (i)~The uniform table $u$ is the average of all $2^{20}$ vertices $q_g$ of
$\mathcal P$, hence lies in its relative interior; so does $e_{\eta_L}(G)=\lambda e_{\eta_g}(G)+(1-\lambda)u$, with
$1-\lambda>0$, for every normalised generator $G$ with $\eta_g<\eta_L$. The rational generators span the real
symmetric $4\times4$ matrices, so $e_\eta(\rho)$ lies in the affine hull of $\mathcal P$ for every $\rho$ and $\eta$;
therefore, if $e_{\eta_L}(\rho)$ lies in the relative interior, then $e_\eta(\rho)\in\mathcal P$ for $\eta$ slightly
below $\eta_L$, i.e.\ $\eta^*(\rho)<\eta_L$. (ii)~Let $x\in\R^4$ be a unit vector not proportional to a critical point.
In the cover every cell has at most one irrational vertex, a star point, and all cells below an apex at a star point
are rational. Follow $x$ down its chain of cells, $x=\sum_ja_jv_j$ with $a_j\ge0$, to the first apex node whose apex
$v_p$ has $a_p>0$. If $v_p$ is rational, the rational diagonal generator $v_pv_p^{\mathsf T}$ has weight $a_p^2>0$ in
$xx^{\mathsf T}$. If $v_p$ is a star point $m$, then $x=a_pm+y$ with $y\ne0$ in the opposite face, and $y$ gives
positive weight to a rational diagonal generator (at the next apex with positive coefficient or in its leaf). If there
is no such apex, then in the leaf either a rational $v_j$ has $a_j>0$, or all weight is on the irrational vertex and
$x\propto m$, which is excluded. A rational generator has rational $\eta_g\le\eta_L$, hence $\eta_g<\eta_L$, and since
all traces of generators are positive, $e_{\eta_L}(xx^{\mathsf T})$ is a convex combination with positive weight on a
point of the relative interior, hence lies in it. (iii)~For an arbitrary state, $e(\rho)=e(\operatorname{Re}\rho)$ and
$\operatorname{Re}\rho=\sum_il_ix_ix_i^{\mathsf T}$ with $l_i>0$ and orthonormal real $x_i$. A noncritical $x_i$ puts
$e_{\eta_L}(\rho)$ in the relative interior by~(ii). If two of the $x_i$ are different critical states $m,m'$, the
exact tables show that their equal mixture is noncontextual strictly below $\eta_L$ (all $15$ pairs), so by~(i) the
midpoint of the segment between $e_{\eta_L}(mm^{\mathsf T})$ and $e_{\eta_L}(m'm'^{\mathsf T})$ lies in the relative
interior. The smallest face of $\mathcal P$ containing a point of the open segment contains the whole segment, hence
the midpoint, so it is $\mathcal P$ itself: every mixture of the two states with positive weights is in the relative
interior, and so is $e_{\eta_L}(\rho)$, a convex combination with positive weight on such a point (this covers
mixtures of three or more critical states as well).
Otherwise $\operatorname{Re}\rho=x_1x_1^{\mathsf T}$ with $x_1$ critical, so $\rho x=0$ for all real, hence all complex,
$x\perp x_1$, and $\rho=x_1x_1^{\mathsf T}$. Finally, each of the six states has an irrational ratio of coordinates, so
none is a ray of the set.

The script \texttt{kern20.A.allstates.eta\_exact\_closed.py} in \texttt{kern20\_allstates/} checks, in exact
arithmetic over $\Q$ and $\Q(\sqrt5)$, all finite inputs (both witnesses on all $2^{20}$ assignments, the
eigenvectors, the trees and the signs of all traces, all marginal identities, the structure of the star points, the
symmetries, the $15$ pair mixtures and the rank of the rational generators; about $2$--$3$\,min); steps (i)--(iii)
are written, not coded.
\end{proof}

The doily consists of the $15$ nontrivial two-qubit Pauli
observables and its $15$ contexts are the lines of the generalised quadrangle $GQ(2,2)$, triples of commuting
observables with product $\pm I$, three of them negative; a context has $N=8$ outcomes and there are $2^{15}$ global
assignments. The parity witness $\lambda(L,t)=[\,pqr=s_L\,]$ ($s_L$ the sign of line~$L$) gives $\lambda\cdot q_g\le12$
for every assignment, since every assignment violates at least three lines (the contextuality degree of the doily
\cite{deBoutray2022}, checked by kernel enumeration in Lean), whereas $\lambda\cdot e_\eta(\rho)=15(1-\eta/2)$ for every state; hence
every state is contextual for $\eta<2/5$. The bound is tight: the uniform mixture of the $640$ assignments with exactly
three violated lines equals $e_{2/5}(I/4)$. At $|00\rangle$ the threshold is exactly $4/9$ (an exact noncontextual
decomposition into $75$ assignments and a rational dual witness with $V=4/5$), so the all-state threshold of the doily
is at least $4/9$; we did not search for the worst state. All these statements are proved in Lean (module
\texttt{NoiseAtlasDoily}, Table~\ref{tab:claims}): the $640$ assignments are listed and their marginals checked by the
kernel, the dual witness at $|00\rangle$ is a cover of weight at least $14$ on each of the $2^{15}$ assignments, and the
tables of $I/4$ and $|00\rangle$ and the product rule are computed from the Pauli matrices over $\Z[i]$; the script
\texttt{doily/doily.A.cf.etasi\_exact.py} gives independent exact certificates.

\paragraph{A caveat on comparisons.} Model~A adds noise $\eta/N$ to each of the $N$ local outcomes, so its effect
depends on the number of outcomes of a context. Comparisons of thresholds \emph{between} scenarios with different
context sizes (for example $0.2394$ for KCBS against $0.2337$ for Yu--Oh) are therefore not invariant and should be read
only within a scenario. For the same reason these thresholds are not comparable with the noise tolerances of
noise-robust inequalities in the generalised framework \cite{KunjwalSpekkens2015,KunjwalSpekkens2018,KSW2017,Kunjwal2020},
which concern a different notion of noncontextuality. Dutra, Baldijão and Terra Cunha \cite{DutraBaldijaoTerraCunha2026}
study how violations of the KCBS and Peres--Mermin inequalities disappear under depolarising noise in sequential
measurements; their thresholds concern the violation of given inequalities, not noncontextuality of all states or
joint measurability.

\paragraph{Lean.}
\begin{itemize}
\item KCBS: \leanid{NoiseThresholds.kcbs_measNoise_cf_eq}, \leanid{NoiseThresholds.kcbs_measNoise_b_pos_iff}, and,
for the passage to all states, $S\le\sqrt5$ for every state with supremum $\sqrt5$ (\leanid{KCBS.S_le_sqrt5},
\leanid{kcbs_S_isLUB}).
\item Mermin--Peres square: \leanid{NoiseAtlas.mp_state00_noncontextual_iff},
\leanid{NoiseAtlasExtra.mp_maxMixed_noncontextual_iff}, \leanid{NoiseAtlasExtra.mp_productRule_contextual_of_lt},
\leanid{NoiseAtlasAll.mp_allStates_noncontextual_of_ge}, \leanid{NoiseAtlasAll.mp_allStates_threshold_bounds},
\leanid{NoiseAtlasAllExact.mp_allStates_threshold_bounds_sqrt17}.
\item CEG-18: \leanid{NoiseAtlas.ceg_measNoise_contextual_of_lt}, \leanid{NoiseAtlas.ceg_maxMixed_noncontextual_iff},
\leanid{NoiseAtlasExtra.ceg_ray_noncontextual_iff}.
\item Mermin's star: \leanid{NoiseAtlasExtra.star_maxMixed_noncontextual_iff},
\leanid{NoiseAtlasExtra.star_productRule_contextual_of_lt}, \leanid{NoiseAtlasExtra.star_ghz_noncontextual_iff},
\leanid{KSJointStar.starKS_lower_of_contextsKSJM}, \leanid{StarStdJMExact.starContextsStdJM_isLeast}.
\item Doily: \leanid{NoiseAtlasDoily.doily_degree}, \leanid{NoiseAtlasDoily.doily_deg3_marginal},
\leanid{NoiseAtlasDoily.doily_productRule_contextual_of_lt}, \leanid{NoiseAtlasDoily.doily_state_contextual_of_lt},
\leanid{NoiseAtlasDoily.doily_maxMixed_noncontextual_iff}, \leanid{NoiseAtlasDoily.doily_state00_noncontextual_iff}.
\end{itemize}
For the maximally mixed states these thresholds are $V_{SI}/(1+V_{SI})$ for the optimal state-independent
inequalities, e.g.\ $V_{SI}=2/7$ for CEG-18 with all contexts \cite{Kleinmann2012}, giving $2/9$ (the coincidence with
the per-state value $2/7$ in Table~\ref{tab:atlas} is accidental); the Lean proofs add the matching noncontextual decompositions, which make them exact. The
linear-programming duality behind all rows is \leanid{StatusPolytope.cf_isGreatest_dual} \cite{ABM2017}.

\section{Formal verification}\label{sec:lean}

All exact statements of Sections~\ref{sec:setting}--\ref{sec:atlas}, except those marked numerical or ``outside
Lean'', are theorems of a Lean~4 library built on Mathlib (Lean \texttt{v4.34.0}, Mathlib tag \texttt{v4.34.0});
Table~\ref{tab:claims} in the appendix lists the Lean names and modules. The library contains no \texttt{sorry}, no
additional axioms, and no \texttt{native\_decide} or \texttt{bv\_decide}; all finite enumerations use
\texttt{decide +kernel}, i.e.\ they are evaluated by the kernel, and identities in $\Q(\sqrt d)$ are closed by
\lean{linear_combination} together with rational bounds on $\sqrt d$. The audit file \texttt{Paper2Audit.lean}
prints the axioms of the declarations behind the statements of Sections~\ref{sec:setting}--\ref{sec:atlas}
(222 declarations; the general lemma \leanid{KSJointBound.sum_trace_nonneg_of_ksjm} is audited in \texttt{Audit.lean});
each depends only on \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
All main declarations of the library are covered by the audit \texttt{Audit.lean}.

\paragraph{Certificate methods.} The proofs follow one pattern: an exact primal object (a noncontextual decomposition
or a joint POVM) and an exact dual object (an inequality, or a positive semidefinite witness), with all numbers in a
ring where the kernel can compute.
\begin{itemize}
\item \emph{Rational certificates and kernel enumeration.} Validity of a noncontextuality inequality is a check over
the $2^{13}=8192$ global assignments (Proposition~\ref{prop:T85}, Theorem~\ref{thm:T98}); for the dichotomies the dual
side is a recursive enumeration of assignments with an integer positivity test for $3\times3$ matrices
(Proposition~\ref{prop:T100}). Matrices are scaled to integers (e.g.\ by 24, 48 or 216). For CEG-18 ($2^{18}$
assignments) the covering of a witness is proved structurally, by nine local checks and linear arithmetic, instead of
by enumeration.
\item \emph{Quadratic fields.} $\Q(\sqrt2)$ (Proposition~\ref{prop:T95}) is handled through a real parameter $s$ with
$s^2=2$; $\Z[\sqrt3]$ (Proposition~\ref{prop:triple}) through Mathlib's computable ring \lean{Zsqrtd 3} with decidable
equality and its embedding in $\R$; in $\Q(\sqrt{33})$ (Theorems~\ref{thm:T98} and~\ref{thm:beta}) weights are $(a+b\sqrt{33})/d$ and each
identity is split into two integer identities, recombined with \lean{linear_combination}, together with rational bounds
on $\sqrt{33}$. For the exact model-F threshold (Proposition~\ref{prop:flip}) the weights lie in the quartic field
$\Q(\sqrt{33},\tau)$, $\tau=\sqrt{18-3\sqrt{33}}$, and are written $(a+b\sqrt{33}+c\tau+d\sqrt{33}\tau)/m$; each
identity splits into four integer identities (using $\tau^2=18-3\sqrt{33}$ and $\sqrt{33}^2=33$), and nonnegativity is
checked at the four corners of a rational box containing $(\sqrt{33},\tau)$. For the Mermin--Peres square
(Section~\ref{sec:hier}) elements of $\Z[\sqrt{17}]$ are pairs of integers with a computable multiplication, the
$LDL^{\mathsf T}$ tests are run on them by the kernel, and signs of $p+q\sqrt{17}$ are transferred to $\R$ by an elementary lemma.
For Mermin's star (Section~\ref{sec:hier}) both certificates for $\eta_c(\text{star})=16/25$ are written over the
Gaussian integers $\Z[i]$ (Mathlib's \lean{GaussianInt}); so are the two-qubit Pauli matrices of the doily, from
which its product rule and its Born tables at $I/4$ and $|00\rangle$ are computed by the kernel.
\item \emph{Geometric reductions.} Complex states are reduced to real ones via $\operatorname{Re}\rho$ and the spectral
theorem for real symmetric matrices in Mathlib; the $B_3$ symmetry reduces to a chamber; a cone lemma propagates
decompositions from the generators of a simplicial cone to its interior.
\item \emph{Clustered dual witness.} For twelve pairs a dual witness has a positivity condition for each of the $4^{12}$
outcome tuples. Splitting the pairs into two clusters of six reduces this to $2\times4^6$ integer $LDL^{\mathsf T}$
tests (Proposition~\ref{prop:T102}); for the sixteen contexts four disjoint clusters give $4\times8^4$ tests
(the bound $\eta_w$), and four overlapping clusters of five contexts give 22528 tests (Proposition~\ref{prop:T105}).
This is an engineering device of the formalisation (a variant of decomposition relaxations), and we make no claim of
novelty for it.
\item \emph{Large joint POVMs.} The joint POVM with 8946 elements (Proposition~\ref{prop:T105}) is stored with one
natural-number literal per element, in which the six entries of the upper triangle, shifted to be nonnegative, occupy
separate 64-bit fields; each marginal is then a single sum of natural numbers, the absence of carries between fields
is proved by \lean{omega}, and the fields of the sum are the sums of the entries. The KS-consistent POVM of
Proposition~\ref{prop:etaA} is stored as 552 $B_3$-orbit representatives and expanded by the kernel, each of the 8192
expanded elements being checked directly. These are standard packing and symmetry-reduction tricks, used here only
to keep kernel checking within memory; we claim no novelty for them.
\end{itemize}
Checking times are given in Appendix~\ref{app:timing}.

\paragraph{What is not formalised.} The numerical values in
Remarks~\ref{rem:t12}, \ref{rem:etac}, \ref{rem:anomaly} and~\ref{rem:flip} (the value $t_{12}\approx0.43822$, the
value $\etac\approx0.5056603234$, the uniqueness of the maximisers of $b$, the model-F threshold at $I/3$ as the root of a
cubic); the ``all states'' value $16/31$ marked \textbf{num} in Table~\ref{tab:atlas}, the thresholds of the
common eigenstates of the contexts (all $24$ attain $2/5$ for the square, all $40$ attain $16/31$ for the star), the
numerical optimum $\approx0.51748$ of the three-copy model for the star and the value $4/13$ of the rays of
Kernaghan's set (Section~\ref{sec:atlas}). Rigorous but
outside Lean (exact certificates checked in Python): $\eta_c(\mathrm{MP})=(34+12\sqrt2)/93$ (over $\Q(\sqrt2)$), the
all-state bound $1/2$ for the square and its all-state threshold $2/5$ (Proposition~\ref{prop:mpall}), the all-state
threshold $2/7$ of CEG-18 (Proposition~\ref{prop:cegall}; Lean gives the lower bound only), the brackets for the KS-consistent thresholds of Mermin's star (Lean gives only
the lower bound $663633/1020920$; its standard threshold $16/25$ is proved in Lean) and of CEG-18, the resulting all-state bound $0.65003503$ for the star
and the sharper all-state bound $13/25$ (over $\Q(i)$), the bracket for the standard threshold of CEG-18
(Section~\ref{sec:hier}), the
narrowed brackets for $\etac$ in Remark~\ref{rem:etac} and for $\eta^{A,\mathrm{KS}}_{JM}$ after
Proposition~\ref{prop:etaA} and in Problem~\ref{prob:ctx}, the pentagon identities of the remark after Corollary~\ref{cor:VSD}, with the all-state threshold $3\sqrt{33}-17$ of
the $16$-ray set and the bound $(6\sqrt{145}-62)/43$ for a $17$-ray set given there, the state-independent efficiency threshold $(13+\sqrt{1033})/48$ of model~D1
(Proposition~\ref{prop:detSI}, over $\Q(\sqrt{1033})$), the lower side of the all-state efficiency threshold
$(4-\sqrt6)/2$ (Proposition~\ref{prop:detall}, over $\Q(\sqrt6)$; the other side is in Lean), and the threshold $16/151$
of Peres' 33 rays at $I/3$ (Problem~\ref{prob:other}); the rows of Table~\ref{tab:atlas} for Kernaghan's set (including
its exact all-state threshold $(108-44\sqrt5)/31$, over $\Q(\sqrt5)$, and the classification of its six critical states,
Proposition~\ref{prop:kern20}, whose last steps are a short written argument), the threshold $2/7$ of the $21$ rays of Lison{\v{e}}k et al.\ (Problem~\ref{prob:other}), the brackets for
$\etaP$ (width $6.0\cdot10^{-121}$, Section~\ref{sec:T100}) and $\etaP(\text{CEG-18})$ (Section~\ref{sec:hier}), the model-F threshold of KCBS (Section~\ref{sec:flip}) and the
Bell visibilities $19/24$ and $223/273$ (Section~\ref{sec:T85}). Also not formalised: the rank of the affine hull of $\mathcal P$ used after
Theorem~\ref{thm:ratio}; the numerical values $\eta^F_c\approx0.46649$, $\eta^{F,\mathrm{KS}}_{JM}\approx0.480491$
(Remark~\ref{rem:flipjm}); for Yu--Oh, that no state is less robust
than $I/3$; the PSLQ and LLL searches for a minimal polynomial of $\etaP$; the explanation via the qubit trine in Section~\ref{sec:pairs}; the
Walsh form of $y^*$ used to explain the factor $(1-\eta)^2$ in Section~\ref{sec:flip}; for model~D1
(Section~\ref{sec:det}), the lower side of the
state-independent value $(-17+\sqrt{1153})/18$ for the face-click defaults. The scripts producing the certificates are in the repository (Python with exact rational
arithmetic where stated).

\section{Discussion and open problems}\label{sec:open}

\paragraph{Experimental relevance.} State-independent contextuality with qutrits has been tested with photons
\cite{Zu2012} and trapped ions \cite{Zhang2013,Leupold2018}. In terms of the visibility $1-\eta$ of model~A, a
state-independent test detects contextuality in the maximally mixed state only for $1-\eta>75/83\approx0.9036$
(Proposition~\ref{prop:T85}), whereas the state-dependent test $(y^*,\psi)$ of Corollary~\ref{cor:VSD} detects it for
$1-\eta>18-3\sqrt{33}\approx0.7663$ (Theorem~\ref{thm:T98}): it tolerates about $2.4$ times more noise of this kind, and
no state and inequality do better. Under independent bit flips with probability $\varepsilon=\eta/2$, the same test works
for $\varepsilon<(1-\sqrt{18-3\sqrt{33}})/2\approx0.0623$, and again no state and inequality do better
(Proposition~\ref{prop:flip}), against $\varepsilon\approx0.0254$
for the maximally mixed state (Remark~\ref{rem:flip}), which is a ceiling for every state-independent test; the optimal
state-independent inequalities of \cite{WangXuWang2026} reach $\varepsilon\approx0.0251$ at perfect detection
\cite{WXWdata}. The price is
that the state must be prepared, so the test is no longer state-independent. The same holds for detector efficiency
(model~D1, Section~\ref{sec:det}): the state-dependent pentagon test on $\psi_E$ works for efficiencies above
$(4-\sqrt6)/2\approx0.7753$, i.e.\ it tolerates a loss $1-\zeta\approx0.2247$, and no state and choice of defaults do
better (Proposition~\ref{prop:detall}), whereas a state-independent test in
this model tolerates, for every choice of defaults, a loss below $1-\zeta^*=(35-\sqrt{1033})/48\approx0.0596$ only
(Proposition~\ref{prop:detSI}), almost four times less. Both numbers refer to independent losses; for losses of whole contexts see
Section~\ref{sec:det}. We do not attempt to map these thresholds onto the error models of the experiments cited.

\paragraph{Open problems.}
\begin{problem}[contexts]\label{prob:ctx}
Determine $\etac$ and $\eta^{A,\mathrm{KS}}_{JM}$ exactly. Lean gives $48263384/95999981\le\etac\le50567/100000$ and
$403418988/736752875\le\eta^{A,\mathrm{KS}}_{JM}\le10953/20000$ (Propositions~\ref{prop:T105} and~\ref{prop:etaA});
exact rational certificates outside Lean give $\etac\in[0.5056602933,\,0.5056608178]$, numerically
$\etac\approx0.5056603234$ (Remark~\ref{rem:etac}), and
$\eta^{A,\mathrm{KS}}_{JM}\in[0.5475645499,\,0.5475645545]$ (after Proposition~\ref{prop:etaA}). A second exact certificate
(\texttt{yuoh\_ksjm\_bracket200.py}) narrows this to a bracket of width $3.5\cdot10^{-200}$,
$\eta^{A,\mathrm{KS}}_{JM}=0.54756454997295887598882109\ldots$; lattice reduction (LLL) on $2950$ digits finds no
integer polynomial of degree at most $100$ with coefficients up to about $10^{14}$ vanishing there, so a minimal
polynomial, if accessible at all, has large degree (a heuristic, not a theorem).
\end{problem}
\begin{problem}[model F at $I/3$]
Prove in Lean that the model-F threshold of $I/3$ is the real root $\approx0.050870$ of $9\eta^3-47\eta^2+81\eta=4$
(Remark~\ref{rem:flip}); at present Lean gives the bracket $[\text{root},\,509/10000]$.
\end{problem}
\begin{problem}[all states]\label{prob:all}
(i)~Prove that the worst-case threshold $16/31$ of Table~\ref{tab:atlas} for Mermin's star holds for all states. The
best upper bound is $13/25$, from a three-copy Hermitian sum-of-squares model (Section~\ref{sec:atlas}; the
observables involve $\sigma_y$), whose numerical optimum $\approx0.51748$ is still above $16/31$.
(ii)~Prove that the maximisers of Theorem~\ref{thm:beta} are unique up to symmetry.
(iii)~Prove in Lean the all-state thresholds known exactly from certificates outside Lean: $2/5$ for the
Mermin--Peres square (Proposition~\ref{prop:mpall}; Lean gives the bracket $[2/5,(63+\sqrt{17})/114]$), $2/7$ for
CEG-18 (Proposition~\ref{prop:cegall}; Lean gives only the lower bound) and $(108-44\sqrt5)/31$ for Kernaghan-20
(Proposition~\ref{prop:kern20}; no bound for Kernaghan's set is formalised, and the certificate needs exact tables
over $\Q(\sqrt5)$ at the irrational threshold). Since state-independent (KS-consistent) models require strictly more
noise for the square, CEG-18 and the star (Section~\ref{sec:atlas}), such proofs need noncontextual models that
depend on $\rho$ nonlinearly, as in the piecewise models of Proposition~\ref{prop:mpall}.
(iv)~Determine the all-state threshold of the doily; we know only that it is at least $4/9$, the exact threshold of
$|00\rangle$ (Section~\ref{sec:atlas}).
\end{problem}
\begin{problem}[twelve pairs]
Determine $t_{12}$ exactly. We know $43/100\le t_{12}\le11/25$ (Lean) and $t_{12}\approx0.4382197556$ (floating point);
no closed form of degree $\le6$ was found.
\end{problem}
\begin{problem}[other state-independent sets]\label{prob:other}
Determine the model-A thresholds of other state-independent contextuality sets, such as Peres' 33
rays, for all states and in Lean. At the maximally mixed state the threshold of Peres' 33 rays is exactly $16/151$
($V_{SI}=16/135$ in the normalisation of Section~\ref{sec:T98}, against $8/83$ and $8/75$ for Yu--Oh), both with the
$40$ maximal cliques of the orthogonality graph ($16$ bases and $24$ orthogonal pairs) as contexts and with the $16$
bases and all $72$ orthogonal pairs: in each case an exact noncontextual decomposition of $e_{16/151}(I/3)$ and a
rational dual witness, whose validity on all $2^{33}$ assignments is checked not by enumeration but by exact
max-sum variable elimination of width $11$ (scripts \texttt{peres33/peres33.A.nc\_mm.eta\_exact.py} and
\texttt{peres33/allpairs\_check.py}, exact certificates outside Lean). The method is that of \cite{Kleinmann2012}
(Theorem~\ref{thm:ratio}); we have not found the value for Peres' set in the literature, but claim no novelty for it.
For a Lean proof the $2^{33}$ assignments are beyond direct kernel enumeration.
The $21$ rays in $\C^6$ with $7$ bases of Lison{\v{e}}k, Badzi{\k{a}}g, Portillo and Cabello \cite{LBPC2014} behave in the same
way in dimension six ($N=64$, $2^{21}$ assignments): every state is contextual for $\eta<2/7$, since model~A multiplies
the quantum value $7$ of their noncontextuality inequality ($\le5$), attained by every state, by $1-\eta$; and
$e_{2/7}(I/6)$ is noncontextual. So $2/7$ is the state-independent threshold, and it is tight. The bound follows
directly from \cite{LBPC2014}; ours is only the explicit noncontextual model at $2/7$, a mixture of six graphs on
seven vertices, each spread uniformly over its $S_7$-orbit ($4774$ assignments in all; script \texttt{lisonek21/lisonek21\_exact.py}, exact, outside Lean).
\end{problem}

\paragraph{Literature search.} The novelty statements of this paper rest on a screening of the 144 works published in
2019--2026 that cite \cite{YuOh2012} (OpenAlex and Semantic Scholar, titles and abstracts), and on targeted searches
for the numbers above; for the scenarios added to Section~\ref{sec:atlas} in version~2 (Kernaghan's set, the doily,
the $21$ rays of Lison{\v{e}}k et al., KCBS under model~F, the Bell visibilities, the CEG-18 dichotomies) we made
separate targeted searches, and the attributions are stated where the results appear. The full texts of
\cite{Zhou2021} and \cite{WangXuWang2026} are not openly accessible; for
\cite{Zhou2021} we used the abstract, for \cite{WangXuWang2026} the abstract and the code and data deposited with it
\cite{WXWdata}.

\section*{Code availability}
The Lean library, the audit file \texttt{Paper2Audit.lean} and the scripts that generate the certificates are
available in version~1.3.0 of the code archive, \href{https://doi.org/10.5281/zenodo.23099654}{doi:10.5281/zenodo.23099654} (all versions: \href{https://doi.org/10.5281/zenodo.22992684}{doi:10.5281/zenodo.22992684}). Build with \texttt{lake build};
check the axioms with \texttt{lake env lean Paper2Audit.lean} from the directory \texttt{lean/}.

\bibliographystyle{unsrt}
\bibliography{refs}

\begin{thebibliography}{10}

\bibitem{Budroni2022}
Costantino Budroni, Adán Cabello, Otfried Gühne, Matthias Kleinmann, and
  Jan-Åke Larsson.
\newblock {Kochen-Specker} contextuality.
\newblock {\em Reviews of Modern Physics}, 94(4):045007, December 2022.

\bibitem{Guhne2023}
Otfried Gühne, Erkka Haapasalo, Tristan Kraft, Juha-Pekka Pellonpää, and
  Roope Uola.
\newblock Colloquium: Incompatible measurements in quantum information science.
\newblock {\em Reviews of Modern Physics}, 95(1):011003, February 2023.

\bibitem{LSW2011}
Yeong-Cherng Liang, Robert~W. Spekkens, and Howard~M. Wiseman.
\newblock Specker’s parable of the overprotective seer: A road to
  contextuality, nonlocality and complementarity.
\newblock {\em Physics Reports}, 506(1-2):1--39, September 2011.

\bibitem{Kunjwal2014}
Ravi Kunjwal.
\newblock A note on the joint measurability of {POVMs} and its implications for
  contextuality, 2014.

\bibitem{XuCabello2019}
Zhen-Peng Xu and Adán Cabello.
\newblock Necessary and sufficient condition for contextuality from
  incompatibility.
\newblock {\em Physical Review A}, 99(2):020103, February 2019.

\bibitem{Selby2023}
John~H. Selby, David Schmid, Elie Wolfe, Ana~Belén Sainz, Ravi Kunjwal, and
  Robert~W. Spekkens.
\newblock Contextuality without incompatibility.
\newblock {\em Physical Review Letters}, 130(23):230201, June 2023.

\bibitem{TavakoliUola2020}
Armin Tavakoli and Roope Uola.
\newblock Measurement incompatibility and steering are necessary and sufficient
  for operational contextuality.
\newblock {\em Physical Review Research}, 2(1):013011, January 2020.

\bibitem{YuOh2012}
Sixia Yu and C.~H. Oh.
\newblock State-independent proof of {Kochen-Specker} theorem with 13 rays.
\newblock {\em Physical Review Letters}, 108(3):030402, January 2012.

\bibitem{CKP2016}
Adán Cabello, Matthias Kleinmann, and José~R Portillo.
\newblock Quantum state-independent contextuality requires 13 rays.
\newblock {\em Journal of Physics A: Mathematical and Theoretical},
  49(38):38LT01, August 2016.

\bibitem{Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em LNCS},
  pages 625--635, 2021.

\bibitem{mathlib20}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proc. 9th ACM SIGPLAN International Conference on Certified
  Programs and Proofs (CPP 2020)}, pages 367--381, 2020.

\bibitem{YuOh2013}
Sixia Yu and C.~H. Oh.
\newblock Quantum contextuality and joint measurement of three observables of a
  qubit, 2013.

\bibitem{Kleinmann2012}
Matthias Kleinmann, Costantino Budroni, Jan-Åke Larsson, Otfried Gühne, and
  Adán Cabello.
\newblock Optimal inequalities for state-independent contextuality.
\newblock {\em Physical Review Letters}, 109(25):250402, December 2012.

\bibitem{LSW2017Erratum}
Yeong-Cherng Liang, Robert~W. Spekkens, and Howard~M. Wiseman.
\newblock Erratum to “specker’s parable of the over-protective seer: A road
  to contextuality, nonlocality and complementarity” [phys. rep. 506 (2011)
  1--39].
\newblock {\em Physics Reports}, 666:110--111, January 2017.

\bibitem{KunjwalGhosh2014}
Ravi Kunjwal and Sibasish Ghosh.
\newblock Minimal state-dependent proof of measurement contextuality for a
  qubit.
\newblock {\em Physical Review A}, 89(4):042118, April 2014.

\bibitem{Busch1986}
Paul Busch.
\newblock Unsharp reality and joint measurements for spin observables.
\newblock {\em Physical Review D}, 33(8):2253--2261, April 1986.

\bibitem{ABM2017}
Samson Abramsky, Rui~Soares Barbosa, and Shane Mansfield.
\newblock Contextual fraction as a measure of contextuality.
\newblock {\em Physical Review Letters}, 119(5):050504, August 2017.

\bibitem{HKR2015}
Teiko Heinosaari, Jukka Kiukas, and Daniel Reitzner.
\newblock Noise robustness of the incompatibility of quantum measurements.
\newblock {\em Physical Review A}, 92(2):022115, August 2015.

\bibitem{DFK2019}
Sébastien Designolle, Máté Farkas, and Jędrzej Kaniewski.
\newblock Incompatibility robustness of quantum measurements: a unified
  framework.
\newblock {\em New Journal of Physics}, 21(11):113053, November 2019.

\bibitem{Uola2015}
Roope Uola, Costantino Budroni, Otfried Gühne, and Juha-Pekka Pellonpää.
\newblock One-to-one mapping between steering and joint measurability problems.
\newblock {\em Physical Review Letters}, 115(23):230402, December 2015.

\bibitem{DSFB2019}
Sébastien Designolle, Paul Skrzypczyk, Florian Fröwis, and Nicolas Brunner.
\newblock Quantifying measurement incompatibility of mutually unbiased bases.
\newblock {\em Physical Review Letters}, 122(5):050402, February 2019.

\bibitem{DesignolleFarkas2026}
S{\'e}bastien Designolle and M{\'a}t{\'e} Farkas.
\newblock $k$-fold unbiased measurements and maximal incompatibility, 2026.

\bibitem{Designolle2025SOS}
S{\'e}bastien Designolle.
\newblock Most incompatible measurements and sum-of-squares optimisation, 2025.

\bibitem{Zhou2021}
Jie Zhou, Hui-Xian Meng, Wei-Min Shang, and Jing-Ling Chen.
\newblock Quantum contextuality of {YO-13} rays.
\newblock {\em Modern Physics Letters A}, 36(12):2150088, March 2021.

\bibitem{WangXuWang2026}
Zijie Wang, Zhen-Peng Xu, and Dong Wang.
\newblock Optimal inequalities for state-independent contextuality with
  imperfect devices.
\newblock {\em Physical Review A}, 113(5):052449, May 2026.

\bibitem{WXWdata}
Zijie Wang, Zhen-Peng Xu, and Dong Wang.
\newblock Dataset and source codes for {Wang} et al. (2026), ``optimal
  inequalities for state-independent contextuality with imperfect devices''.
\newblock Zenodo, dataset, CC BY 4.0, 2026.
\newblock doi:10.5281/zenodo.20255123.

\bibitem{KunjwalSpekkens2015}
Ravi Kunjwal and Robert~W. Spekkens.
\newblock From the {Kochen--Specker} theorem to noncontextuality inequalities
  without assuming determinism.
\newblock {\em Physical Review Letters}, 115:110403, 2015.

\bibitem{KunjwalSpekkens2018}
Ravi Kunjwal and Robert~W. Spekkens.
\newblock From statistical proofs of the {Kochen--Specker} theorem to
  noise-robust noncontextuality inequalities.
\newblock {\em Physical Review A}, 97:052110, 2018.

\bibitem{KSW2017}
Anirudh Krishna, Robert~W. Spekkens, and Elie Wolfe.
\newblock Deriving robust noncontextuality inequalities from algebraic proofs
  of the {Kochen--Specker} theorem: the {Peres--Mermin} square.
\newblock {\em New Journal of Physics}, 19:123031, 2017.

\bibitem{Kunjwal2020}
Ravi Kunjwal.
\newblock Hypergraph framework for irreducible noncontextuality inequalities
  from logical proofs of the {Kochen--Specker} theorem.
\newblock {\em Quantum}, 4:219, 2020.

\bibitem{EchenimMhalla2023}
Mnacho Echenim and Mehdi Mhalla.
\newblock A formalization of the chsh inequality and tsirelson's upper-bound in
  isabelle/hol, 2023.

\bibitem{SiddiqueMian2026}
Shayaan Siddique and Ibrahim Mian.
\newblock Machine-checked certificates for the geometric half of the minimum
  kochen-specker bound, 2026.

\bibitem{AxQM2026}
Weichen~Winston Yin, Jacob~M. Taylor, Dirk~R. Englund, and Frank H.~L. Koppens.
\newblock Axqm: A textbook-scale benchmark for formal proof synthesis in a
  library of finite-dimensional quantum mechanics, 2026.

\bibitem{ZhaoYu2026}
Tianrun Zhao and Nengkun Yu.
\newblock Formalizing {CHSH} rigidity in {Lean} 4, 2026.

\bibitem{Postanovsky2026CF}
Igor Postanovsky.
\newblock The contextual fraction over all states: exact ranges for the
  {Yu--Oh} and {KCBS} sets, cohomological thresholds for sign systems, and a
  {Lean}~4 formalization.
\newblock Preprint, Zenodo, 2026.
\newblock
  \href{https://doi.org/10.5281/zenodo.22994384}{doi:10.5281/zenodo.22994384}
  (all versions); theorem numbers refer to version~1,
  \href{https://doi.org/10.5281/zenodo.22994385}{doi:10.5281/zenodo.22994385}.

\bibitem{GPC2023}
Junior~R. Gonzales-Ureta, Ana Predojević, and Adán Cabello.
\newblock Optimal and tight bell inequalities for state-independent
  contextuality sets.
\newblock {\em Physical Review Research}, 5(1):L012035, March 2023.

\bibitem{CSW14}
Ad{\'a}n Cabello, Simone Severini, and Andreas Winter.
\newblock Graph-theoretic approach to quantum correlations.
\newblock {\em Phys. Rev. Lett.}, 112:040401, 2014.

\bibitem{KK2012}
Pawe{\l} Kurzy{\'n}ski and Dagomir Kaszlikowski.
\newblock Contextuality of almost all qutrit states can be revealed with nine
  observables.
\newblock {\em Phys. Rev. A}, 86(4):042125, 2012.

\bibitem{ADGL2002}
A.~Ac{\'i}n, T.~Durt, N.~Gisin, and J.~I. Latorre.
\newblock Quantum nonlocality in two three-level systems.
\newblock {\em Physical Review A}, 65:052325, 2002.

\bibitem{MethotScarani2007}
A.~A. M{\'e}thot and V.~Scarani.
\newblock An anomaly of non-locality.
\newblock {\em Quantum Information and Computation}, 7:157--170, 2007.

\bibitem{GargMermin1987}
Anupam Garg and N.~D. Mermin.
\newblock Detector inefficiencies in the {Einstein}-{Podolsky}-{Rosen}
  experiment.
\newblock {\em Physical Review D}, 35(12):3831--3835, 1987.

\bibitem{Eberhard1993}
Philippe~H. Eberhard.
\newblock Background level and counter efficiencies required for a
  loophole-free {Einstein}-{Podolsky}-{Rosen} experiment.
\newblock {\em Physical Review A}, 47(2):R747--R750, 1993.

\bibitem{Larsson2002}
J.-{\AA}. Larsson.
\newblock A {Kochen}-{Specker} inequality.
\newblock {\em Europhysics Letters}, 58(6):799--805, 2002.

\bibitem{XiangHong2013}
Yang Xiang and Fang-Yu Hong.
\newblock Minimum detection efficiency for the loophole-free confirmation of
  quantum contextuality.
\newblock {\em Chinese Physics B}, 22(11):110302, 2013.

\bibitem{KDL2015}
Janne~V. Kujala, Ehtibar~N. Dzhafarov, and Jan-{\AA}ke Larsson.
\newblock Necessary and sufficient conditions for an extended noncontextuality
  in a broad class of quantum mechanical systems.
\newblock {\em Physical Review Letters}, 115(15):150401, 2015.

\bibitem{Zhang2013}
X.~Zhang, M.~Um, J.~Zhang, S.~An, Y.~Wang, D.-L. Deng, C.~Shen, L.-M. Duan, and
  K.~Kim.
\newblock State-independent experimental test of quantum contextuality with a
  single trapped ion.
\newblock {\em Physical Review Letters}, 110:070401, 2013.

\bibitem{KCBS08}
Alexander~A. Klyachko, M.~Ali Can, Sinem Binicio{\u{g}}lu, and Alexander~S.
  Shumovsky.
\newblock Simple test for hidden variables in spin-1 systems.
\newblock {\em Phys. Rev. Lett.}, 101:020403, 2008.

\bibitem{AQBCC13}
Mateus Ara{\'u}jo, Marco~T{\'u}lio Quintino, Costantino Budroni, Marcelo
  Terra~Cunha, and Ad{\'a}n Cabello.
\newblock All noncontextuality inequalities for the $n$-cycle scenario.
\newblock {\em Phys. Rev. A}, 88:022118, 2013.

\bibitem{QBHB2016}
Marco~T{\'u}lio Quintino, Joseph Bowles, Flavien Hirsch, and Nicolas Brunner.
\newblock Incompatible quantum measurements admitting a local-hidden-variable
  model.
\newblock {\em Physical Review A}, 93:052115, 2016.

\bibitem{BeneVertesi2018}
Erika Bene and Tam{\'a}s V{\'e}rtesi.
\newblock Measurement incompatibility does not give rise to {Bell} violation in
  general.
\newblock {\em New Journal of Physics}, 20(1):013021, 2018.

\bibitem{DutraBaldijaoTerraCunha2026}
Arthur C.~R. Dutra, Roberto~D. Baldij{\~a}o, and Marcelo Terra~Cunha.
\newblock How quantum contextuality disappears in the classical limit, 2026.
\newblock arXiv:2604.24735 [quant-ph].

\bibitem{Zu2012}
C.~Zu, Y.-X. Wang, D.-L. Deng, X.-Y. Chang, K.~Liu, P.-Y. Hou, H.-X. Yang, and
  L.-M. Duan.
\newblock State-independent experimental test of quantum contextuality in an
  indivisible system.
\newblock {\em Physical Review Letters}, 109:150401, 2012.

\bibitem{Leupold2018}
F.~M. Leupold, M.~Malinowski, C.~Zhang, V.~Negnevitsky, J.~Alonso, A.~Cabello,
  and J.~P. Home.
\newblock Sustained state-independent quantum contextual correlations from a
  single ion.
\newblock {\em Physical Review Letters}, 120:180401, 2018.

\end{thebibliography}

\appendix
\section{Statements and Lean declarations}\label{app:lean}

All names are in the namespace \lean{SigmaStar}; modules are files \texttt{lean/SigmaStar/<Module>.lean}.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright}p{0.27\textwidth}>{\raggedright}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}@{}}
\caption{Statements of Sections~\ref{sec:setting}--\ref{sec:atlas} and their Lean counterparts. All modules listed
are part of version 1.3.0 of the code archive.}\label{tab:claims}\\
\toprule
statement & main Lean declarations & module \\
\midrule
\endfirsthead
\toprule
statement & main Lean declarations & module \\
\midrule
\endhead
\bottomrule
\endlastfoot
Theorem~\ref{thm:ratio} (threshold $V/(1+V)$) & \leanid{NoiseRobustness.ncLevels_eq_Icc},
\leanid{NoiseRobustness.noisy_noncontextual_iff_of_isLUB}, \leanid{NoiseRobustness.sInf_ncLevels_eq},
\leanid{NoiseRobustness.one_mem_mix_iff_of_witness}, \leanid{NoiseRobustness.bellCover_ratio},
\leanid{NoiseRobustness.cf_noisy_le} & \texttt{NoiseRobustness} \\
Theorem~\ref{thm:ratio}, atlas rows as instances & \leanid{NoiseRobustness.mp_state00_threshold_eq_ratio},
\leanid{NoiseRobustness.yuOh_maxMixed_threshold_eq_ratio}, \leanid{NoiseRobustness.ceg_maxMixed_threshold_eq_ratio} &
\texttt{NoiseRobustness} \\
Lemma~\ref{lem:marg} (marginals; in Lean for the context \lean{rayCtx x} of each ray $x$) &
\leanid{YuOhWindow.sum_ctxEffect_testBit}, \leanid{YuOhWindow.trace_mul_ctxEffect} &
\texttt{YuOhWindow} \\
Proposition~\ref{prop:T85} ($8/83$, recovered) & \leanid{MeasurementNoise.yuOh_measNoise_ncf_isGreatest}, \leanid{MeasurementNoise.yuOh_measNoise_cf_pos_iff} &
\texttt{MeasurementNoise} \\
Theorem~\ref{thm:T98}, lower side & \leanid{NoiseThresholds.yuOh_measNoise_b_pos_of_lt} & \texttt{NoiseThresholds} \\
Theorem~\ref{thm:T98}, reduction to real states & \leanid{YuOhNoiseSharp.densityProb_eq_convex} & \texttt{YuOhNoiseSharp} \\
Theorem~\ref{thm:T98} & \leanid{YuOhNoiseExact.yuOh_measNoise_threshold_isLeast}, \leanid{YuOhNoiseExact.yuOh_measNoise_threshold_exact},
\leanid{YuOhNoiseExact.yuOh_measNoise_noncontextual_exact} & \texttt{YuOhNoiseExact} \\
Corollary~\ref{cor:VSD} ($V_{SD}$) & \leanid{YuOhStateDependent.yuOh_stateDependent_violation_isGreatest}, \leanid{YuOhStateDependent.yuOh_stateDependent_witness},
\leanid{YuOhStateDependent.yuOh_stateDependent_value_le} & \texttt{YuOhStateDependent} \\
Theorem~\ref{thm:beta} ($b(\eta)$) & \leanid{YuOhNoiseProfile.yuOh_b_isLeast}, \leanid{YuOhNoiseProfile.yuOh_b_eq},
\leanid{YuOhNoiseProfile.kinkOne}, \leanid{YuOhNoiseProfile.yuOh_b_ge}, \leanid{YuOhNoiseProfile.bFormula_kink_eq} &
\texttt{YuOhNoiseProfile} \\
Theorem~\ref{thm:beta}, the two maximisers & \leanid{NoiseThresholds.yuOh_measNoise_cf_ge_zero},
\leanid{NoiseThresholds.yuOh_measNoise_cf_ge_tStar} & \texttt{NoiseThresholds} \\
Remark~\ref{rem:anomaly} (anomaly) & \leanid{YuOhNoiseAnomaly.yuOh_edgeState_cf_eq}, \leanid{YuOhNoiseAnomaly.yuOh_noise_anomaly},
\leanid{YuOhNoiseAnomaly.yuOh_psi_cf_eq_at}, \leanid{NoiseThresholds.kcbs_measNoise_cf_eq},
\leanid{NoiseRobustness.kcbs_measNoise_cf_mono} (KCBS contrast) &
\texttt{YuOhNoiseAnomaly}, \texttt{NoiseThresholds}, \texttt{NoiseRobustness} \\
Proposition~\ref{prop:flip}(a) ($\eta^F_b$, exact) & \leanid{YuOhFlipNoise.yWit_flip_value}, \leanid{YuOhFlipNoise.yuOh_flip_psi_contextual_of_lt},
\leanid{YuOhFlipExact.yuOh_flip_threshold_exact}, \leanid{YuOhFlipExact.yuOh_flip_noncontextual_density_of_exact_le},
\leanid{YuOhFlipSharp.yuOh_flip_noncontextual_of_le}, \leanid{YuOhFlipSharp.yuOh_flip_threshold_bounds} &
\texttt{YuOhFlipNoise}, \texttt{YuOhFlipExact}, \texttt{YuOhFlipSharp} \\
Proposition~\ref{prop:flip}(b), (c) & \leanid{YuOhFlipNoise.yuOh_flip_mixed_contextual_of_cubic_lt}, \leanid{YuOhFlipNoise.yuOh_flip_mixed_noncontextual},
\leanid{YuOhFlipNoise.sum_flipEffect_testBit}, \leanid{YuOhFlipNoise.not_flipContextsStdJM_of_lt},
\leanid{YuOhFlipSharp.yuOh_flip_window} & \texttt{YuOhFlipNoise}, \texttt{YuOhFlipSharp} \\
Section~\ref{sec:flip}, $k$-body damping $(1-\eta)^k$ & \leanid{NoiseRobustness.flip_value_walsh},
\leanid{NoiseRobustness.flip_value_homogeneous} & \texttt{NoiseRobustness} \\
Remark~\ref{rem:flipjm} (model~F, joint measurability) & \leanid{YuOhFlipJM.etaFc_le_of_flipContextsStdJM},
\leanid{YuOhFlipJM.etaFKS_le_of_flipContextsKSJM}, \leanid{YuOhFlipJM.flip_sq_lt_of_flipContextsStdJM},
\leanid{YuOhFlipJM.flip_sq_lt_of_flipContextsKSJM} & \texttt{YuOhFlipJM} \\
Proposition~\ref{prop:det} (detectors, $(4-\sqrt6)/2$, lower side) & \leanid{YuOhDetectorNoise.pentagon_cover},
\leanid{YuOhDetectorNoise.yPent_det_value}, \leanid{YuOhDetectorNoise.yPent_det_value_psiE},
\leanid{YuOhDetectorNoise.yuOh_det_psiE_contextual_of_gt} & \texttt{YuOhDetectorNoise} \\
Proposition~\ref{prop:T95} ($(15-6\sqrt2)/17$) & \leanid{YuOhIncompat.jointlyMeasurable_iff}, \leanid{YuOhIncompat.jointlyMeasurable_three_iff} &
\texttt{YuOhIncompat} \\
Proposition~\ref{prop:triple}(a) ($1/2$) & \leanid{YuOhJointMeas.rayConsistentJM_iff}, \leanid{YuOhJointMeas.isLeast_rayConsistentJM},
\leanid{YuOhJointMeas.isLeast_rayConsistentJM_triple} & \texttt{YuOhJointMeas} \\
Proposition~\ref{prop:triple}(b) ($2\sqrt3/9$) & \leanid{YuOhPairsStdJM.isLeast_stdJM_triple}, \leanid{YuOhPairsStdJM.StdJM.of_rayConsistentJM},
\leanid{YuOhPairsStrict.stdJM_mono} &
\texttt{YuOhPairsStdJM}, \texttt{YuOhPairsStrict} \\
Proposition~\ref{prop:T102} ($t_{12}$) & \leanid{YuOhPairsStrict.stdJM_pairs_bounds_strict}, \leanid{YuOhPairsStrict.stdJM_mono},
\leanid{YuOhPairsStrict.two_fifths_le_of_stdJM_four} & \texttt{YuOhPairsStrict} \\
Proposition~\ref{prop:T100} ($\etaP$) & \leanid{YuOhDichotomyJM.dichotomyJM_threshold}, \leanid{YuOhDichotomyJM.etaLo_le_of_dichotomyJM},
\leanid{YuOhDichotomyJM.dichotomyJM_of_etaHi_le} & \texttt{YuOhDichotomyJM} \\
Proposition~\ref{prop:T105} (bracket for $\etac$) & \leanid{YuOhContextsJM.etaLower_le_of_contextsStdJM},
\leanid{YuOhContextsJM.not_contextsStdJM_of_lt_etaLower}, \leanid{YuOhContextsJM.contextsStdJM_etaHi},
\leanid{YuOhContextsJM.contextsStdJM_of_etaHi_le}, \leanid{YuOhContextsJM.contextsStdJM_bracket} &
\texttt{YuOhContextsLower}, \texttt{YuOhContextsUpper}, \texttt{YuOhContextsBracket} \\
Proposition~\ref{prop:T105} ($\etac\ge\eta_w$) & \leanid{YuOhWindowWide.etaWide_le_of_contextsStdJM},
\leanid{YuOhWindowWide.not_contextsStdJM_of_lt_etaWide}, \leanid{YuOhWindowWide.not_contextsStdJM_half} &
\texttt{YuOhWindowWide} \\
Proposition~\ref{prop:etaA} ($\eta^{A,\mathrm{KS}}_{JM}$) & \leanid{YuOhContextsKS.contextsKSJM_bracket},
\leanid{YuOhContextsKS.etaKS_le_of_contextsKSJM}, \leanid{YuOhContextsKS.contextsKSJM_etaKSHi},
\leanid{YuOhContextsKS.ContextsKSJM.contextsStdJM}, \leanid{YuOhContextsKS.one_mem_stateNCWeights_of_contextsKSJM} &
\texttt{YuOhContextsKS} \\
Proposition~\ref{prop:etaA} (strict separation) & \leanid{YuOhContextsSeparation.contextsStdJM_and_not_contextsKSJM},
\leanid{YuOhContextsSeparation.contextsKSJM_strictly_stronger} & \texttt{YuOhContextsSeparation} \\
Corollary~\ref{cor:window} (window) & \leanid{YuOhContextsJM.yuOh_window_lower}, \leanid{YuOhWindowWide.yuOh_window_wide},
\leanid{YuOhWindow.yuOh_window}, \leanid{YuOhWindow.dichotomyJM_of_contextsStdJM}, \leanid{YuOhWindow.ContextsStdJM.mono},
\leanid{YuOhWindow.yuOh_window_quarter} & \texttt{YuOhContextsLower}, \texttt{YuOhWindowWide}, \texttt{YuOhWindow} \\
Table~\ref{tab:atlas} (KCBS, all states: $\CF$ for every state, $S\le\sqrt5$ with supremum $\sqrt5$) &
\leanid{NoiseThresholds.kcbs_measNoise_cf_eq}, \leanid{NoiseThresholds.kcbs_measNoise_b_pos_iff},
\leanid{kcbs_S_isLUB}, \leanid{KCBS.S_le_sqrt5} & \texttt{NoiseThresholds}, \texttt{KCBSClass}, \texttt{KCBSStatus} \\
Table~\ref{tab:atlas} (other scenarios) &
\leanid{NoiseAtlas.mp_state00_noncontextual_iff}, \leanid{NoiseAtlas.ceg_measNoise_contextual_of_lt},
\leanid{NoiseAtlas.ceg_maxMixed_noncontextual_iff} & \texttt{NoiseAtlas} \\
Table~\ref{tab:atlas} (other scenarios) & \leanid{NoiseAtlasExtra.contextual_of_zero_cover},
\leanid{NoiseAtlasExtra.mp_maxMixed_noncontextual_iff}, \leanid{NoiseAtlasExtra.mp_productRule_contextual_of_lt},
\leanid{NoiseAtlasExtra.ceg_ray_noncontextual_iff}, \leanid{NoiseAtlasExtra.star_maxMixed_noncontextual_iff},
\leanid{NoiseAtlasExtra.star_productRule_contextual_of_lt}, \leanid{NoiseAtlasExtra.star_ghz_noncontextual_iff} &
\texttt{NoiseAtlasExtra} \\
Table~\ref{tab:atlas}, Section~\ref{sec:atlas} (doily: degree $3$; $2/5$ for all states, tight at $I/4$ by the $640$
assignments; $4/9$ at $|00\rangle$) & \leanid{NoiseAtlasDoily.doily_degree},
\leanid{NoiseAtlasDoily.doily_productRule_contextual_of_lt}, \leanid{NoiseAtlasDoily.doily_state_contextual_of_lt},
\leanid{NoiseAtlasDoily.doily_card_deg3}, \leanid{NoiseAtlasDoily.doily_deg3_marginal},
\leanid{NoiseAtlasDoily.doily_maxMixed_noncontextual_iff}, \leanid{NoiseAtlasDoily.doily_maxMixed_threshold_eq_ratio},
\leanid{NoiseAtlasDoily.doily_state00_noncontextual_iff}, \leanid{NoiseAtlasDoily.doily_state00_threshold_eq_ratio},
\leanid{NoiseAtlasDoily.doilyLine_prod}, \leanid{NoiseAtlasDoily.doilyRule_proj_eq_zero},
\leanid{NoiseAtlasDoily.doilyBornMix_eq}, \leanid{NoiseAtlasDoily.doilyBorn00_eq} & \texttt{NoiseAtlasDoily} \\
Table~\ref{tab:atlas} (Mermin--Peres, all states) & \leanid{NoiseAtlasAll.mp_allStates_noncontextual_of_ge},
\leanid{NoiseAtlasAll.mp_allStates_threshold_bounds} & \texttt{NoiseAtlasAll} \\
Table~\ref{tab:atlas}, Section~\ref{sec:atlas} (Mermin--Peres, all states $\le(63+\sqrt{17})/114$) &
\leanid{NoiseAtlasAllExact.allStatesNC_of_mpContextsKSJM},
\leanid{NoiseAtlasAllExact.mp_allStates_noncontextual_of_sqrt17_le},
\leanid{NoiseAtlasAllExact.mp_allStates_threshold_bounds_sqrt17} & \texttt{NoiseAtlasAllExact} \\
Section~\ref{sec:hier} (Mermin--Peres, Std-JM $\subsetneq$ KS-JM) & \leanid{NoiseHierarchy.mpKS_lower_of_contextsKSJM},
\leanid{NoiseHierarchy.mpContextsKSJM_bracket}, \leanid{NoiseHierarchy.mpContextsStdJM_29_50},
\leanid{NoiseHierarchy.mpContextsKSJM_strictly_stronger} & \texttt{NoiseHierarchy} \\
Section~\ref{sec:hier} (Mermin--Peres, $\eta^{\mathrm{KS}}_{JM}=(63+\sqrt{17})/114$) &
\leanid{KSJointMPExact.mpContextsKSJM_isLeast}, \leanid{KSJointMPExact.mpContextsKSJM_iff},
\leanid{KSJointMPExact.noiseHierarchy_mpKS_exact_lower}, \leanid{KSJointMPExact.mpContextsKSJM_sqrt17},
\leanid{KSJointMPExact.mpContextsKSJM_mono}, \leanid{KSJointExact.noiseHierarchy_mpKS_lower} &
\texttt{KSJointMPLower}, \texttt{KSJointMPUpper}, \texttt{KSJointMPExact}, \texttt{KSJointExact} \\
Section~\ref{sec:atlas} (CEG-18, KS-JM lower bound; weak duality) & \leanid{KSJointBound.sum_trace_nonneg_of_ksjm}
(the witness check for CEG-18 is outside Lean) & \texttt{KSJointBound} \\
Section~\ref{sec:atlas} (Mermin's star, KS-JM $\ge663633/1020920$) & \leanid{KSJointStar.starKS_lower_of_contextsKSJM},
\leanid{KSJointStar.not_starContextsKSJM_of_lt} & \texttt{KSJointStar} \\
Section~\ref{sec:hier} (Mermin's star, $\eta_c=16/25$; Std-JM $\subsetneq$ KS-JM) &
\leanid{StarStdJM.starStd_lower_of_contextsStdJM}, \leanid{StarStdJM.not_starContextsStdJM_of_lt},
\leanid{StarStdJM.starContextsStdJM_16_25}, \leanid{StarStdJM.starContextsStdJM_mono},
\leanid{StarStdJMExact.starContextsStdJM_isLeast}, \leanid{StarStdJMExact.starContextsStdJM_iff},
\leanid{StarStdJMExact.starContextsStdJM_and_not_contextsKSJM} &
\texttt{StarStdJMDefs}, \texttt{StarStdJMLower}, \texttt{StarStdJMUpper} (with \texttt{StarStdJMData}, \texttt{StarStdJMLeaf0}--\texttt{4}),
\texttt{StarStdJMExact} \\
Section~\ref{sec:atlas} (LP duality) & \leanid{StatusPolytope.cf_isGreatest_dual} & \texttt{StatusPolytope} \\
Remarks~\ref{rem:t12}, \ref{rem:flip}; the value $\etac\approx0.5056603234$ in Remark~\ref{rem:etac}; uniqueness in
Remark~\ref{rem:anomaly}; lower side of the face-click value $(-17+\sqrt{1153})/18$ (Section~\ref{sec:det})
& --- (numerical) & --- \\
Section~\ref{sec:hier} ($\eta_c(\mathrm{MP})=(34+12\sqrt2)/93$), Section~\ref{sec:atlas} (square: all states $\le1/2$;
KS-JM brackets for the star and CEG-18; star: all states $\le0.65003503$), Proposition~\ref{prop:detSI} (model~D1,
$(13+\sqrt{1033})/48$) & --- (exact certificates outside Lean) & --- (scripts) \\
Proposition~\ref{prop:mpall} (square: all-state threshold $2/5$; lower side in Lean:
\leanid{NoiseAtlas.mp_state00_noncontextual_iff}), Proposition~\ref{prop:cegall} (CEG-18: all-state threshold $2/7$;
lower side in Lean: \leanid{NoiseAtlasExtra.ceg_ray_noncontextual_iff}), Remark after Corollary~\ref{cor:VSD}
(pentagon witness), Problem~\ref{prob:ctx} (bracket of width $3.5\cdot10^{-200}$) &
--- (exact certificates outside Lean) & --- (scripts) \\
Remark~\ref{rem:etac} ($\etac$, bracket of width $5.2\cdot10^{-7}$); Proposition~\ref{prop:detall} (model~D1, all
states and defaults, $(4-\sqrt6)/2$; the contextual side is Proposition~\ref{prop:det} in Lean); Section~\ref{sec:atlas}
(star: all states $\le13/25$); Section~\ref{sec:hier} (CEG-18: bracket for $\eta_c$, Std-JM $\subsetneq$ KS-JM);
Problem~\ref{prob:other} (Peres' 33 rays at $I/3$: $16/151$) &
--- (exact certificates outside Lean) & --- (scripts) \\
Table~\ref{tab:atlas} (Kernaghan-20: $1/5$ at $I/4$); Proposition~\ref{prop:kern20} (Kernaghan-20: all states exactly
$(108-44\sqrt5)/31$, six critical states); Problem~\ref{prob:other} (21 rays of Lison{\v{e}}k et al.:
$2/7$); Section~\ref{sec:hier} (CEG-18 dichotomies: bracket for $\etaP$); Section~\ref{sec:flip} (KCBS, model~F);
Section~\ref{sec:T85} (Bell visibilities $19/24$, $223/273$) &
--- (exact certificates outside Lean) & --- (scripts) \\
Section~\ref{sec:T100} (Yu--Oh dichotomies: bracket of width $6.0\cdot10^{-121}$ for $\etaP$, inside the bracket of
Proposition~\ref{prop:T100}) & --- (exact certificate outside Lean) & --- (script) \\
\end{longtable}
}

\paragraph{Lean statements.} We reproduce the main statements verbatim. \lean{YuOhDensity} is a positive semidefinite
complex $3\times3$ matrix of trace one; \texttt{StateNCWeights}~$\eta$~\texttt{p} is the set of noncontextual weights of the model
$e_\eta$ with ideal statistics $p$, so that $1\in$ \lean{StateNCWeights} means $\CF=0$ (\texttt{FlipNCWeights} is the same for
model~F); \lean{ContextsStdJM} and \lean{ContextsKSJM} are the two notions of Definition~\ref{def:jm} for the sixteen
noisy contexts of model~A; \lean{MPContextsKSJM} is the analogue of \lean{ContextsKSJM} for the six noisy
contexts of the Mermin--Peres square.
{\small
\begin{verbatim}
theorem YuOhNoiseExact.yuOh_measNoise_threshold_isLeast :
    IsLeast {η : ℝ | η ≤ 1 ∧ ∀ D : YuOhDensity,
      (1 : ℝ) ∈ StateNCWeights η (densityProb D)} (3 * √33 - 17)

-- bFormula η = max 0 (max (2/3 - 19*η/6) ((√33 - 3)/6 - (6 + √33)*η/6))
theorem YuOhNoiseProfile.yuOh_b_isLeast {η : ℝ} (h0 : 0 ≤ η) (h1 : η ≤ 1) :
    IsLeast {c : ℝ | ∀ D : YuOhDensity,
      ∃ t ∈ StateNCWeights η (densityProb D), 1 - t ≤ c} (bFormula η)

theorem YuOhFlipExact.yuOh_flip_threshold_exact :
    IsLeast {η : ℝ | η ≤ 1 ∧ ∀ D : YuOhDensity,
      (1 : ℝ) ∈ FlipNCWeights η (densityProb D)} (1 - √(18 - 3 * √33))

theorem YuOhContextsJM.yuOh_window_lower {η : ℝ} (h0 : 3 * √33 - 17 ≤ η)
    (h1 : η < 48263384 / 95999981) :
    (∀ D : YuOhDensity,
      (1 : ℝ) ∈ NoiseThresholds.StateNCWeights η (YuOhNoiseSharp.densityProb D)) ∧
      ¬ ContextsStdJM η

theorem YuOhContextsJM.contextsStdJM_bracket : -- etaHi = 50567/100000
    (∀ η : ℝ, (etaHi : ℝ) ≤ η → η ≤ 1 → ContextsStdJM η) ∧
      (∀ η : ℝ, ContextsStdJM η → (48263384 / 95999981 : ℝ) ≤ η)

theorem YuOhContextsSeparation.contextsStdJM_and_not_contextsKSJM :
    ContextsStdJM (50567 / 100000) ∧ ¬ ContextsKSJM (50567 / 100000)

theorem KSJointMPExact.mpContextsKSJM_isLeast :
    IsLeast {η : ℝ | NoiseHierarchy.MPContextsKSJM η} ((63 + Real.sqrt 17) / 114)
\end{verbatim}
}

\paragraph{Checking times.}\label{app:timing} On a desktop computer running other processes: about 15\,s
(Corollary~\ref{cor:window}) to 3\,min (Proposition~\ref{prop:T102}) for most modules, 7--9\,min for the older cone
certificates, and about 35\,s for \texttt{NoiseRobustness}, and 1\,min (11\,GB), 1.7, 2, 4.5, 6 and 29\,min (10\,GB) for \texttt{YuOhDetectorNoise}, \texttt{YuOhContextsLower}, \texttt{YuOhFlipExact}, \texttt{NoiseAtlasAll},
\texttt{YuOhContextsUpper}, \texttt{YuOhContextsKS}; about 2--10\,min for \texttt{NoiseHierarchy}, 8\,min for
\texttt{YuOhFlipJM}, about 3 and 3--4\,min for \texttt{KSJointMPLower} and \texttt{KSJointMPUpper}, about 1\,min
for \texttt{KSJointExact}, about 11\,s for \texttt{NoiseAtlasAllExact}, about 20--27\,min (8\,GB) for
\texttt{KSJointStar}, about 7\,min (5.5\,GB) for \texttt{StarStdJMLower}, and about 40\,min in total for
\texttt{StarStdJMUpper} (five leaf modules \texttt{StarStdJMLeaf0}--\texttt{4} of about 8\,min each and about
2\,min for the bridge); about 4\,min (7.3\,GB) for \texttt{NoiseAtlasDoily}.

\end{document}